\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperTitle}{Cancellation and Rank Exponents of Two-Row Specht Invariants}
\newcommand{\VersionDate}{31 December 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries \PaperTitle}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace \VersionDate}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\allowdisplaybreaks[1]

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
We study invariant trilinear forms on the complex Specht module
$[N-t,t]$ for $N\ge3t$ and $t/N\to\alpha\in(0,1/3]$.
In the intersection basis, the normalized log rank of a sum can
fall a fixed amount below that of its highest-rank summand only
if a positive fraction of the coefficients are nonzero.
We determine the exponent of each basis element using Taylor
expansions at just two points.
For arbitrary combinations a variational formula approximates
normalized log rank uniformly, also for border and asymptotic rank.
At each spectral point we optimize over recurrences on the
coefficients. Root multiplicities prescribe lengths of Taylor
expansions whose limiting profiles are concave. A bound on the
total length and a sharp support inequality explain the sparse case.
For fixed $\alpha$ and positive degree $D=\lfloor t/2\rfloor$, the variational
sublevel sets, with zero adjoined, are linear subspaces defined
over the rationals.
A single set of at most $D+1$ spectral points determines the
variational value exactly for every input of that degree.
\end{abstract}

\section{How much cancellation is possible?}\label{sec:intro}

Take the complex Specht module $[N-t,t]$ of the symmetric group
on $N$ letters. For $N\ge3t$ the invariant trilinear forms have
an intersection basis $F_0,\ldots,F_D$, where $D=\lfloor t/2\rfloor$.
Write $R$ for tensor rank and take
\[
 T=\sum_{i=0}^D c_i F_i,\qquad S=\{i:c_i\ne0\}\ne\varnothing .
\]
How far below the largest $R(F_i)$ for $i\in S$ can $R(T)$ fall?
We measure the difference on the scale of $\log R/N$, with
logarithms to base two. Throughout the asymptotic statements
$N\to\infty$ and $t/N\to\alpha\in(0,1/3]$ within $N\ge3t$.

\paragraph{Sparse combinations.}
Our first answer is independent of the coefficient values.
For any prescribed upper bound $w_D=o(D)$, uniformly for
$1\le |S|\le w_D$,
\[
 \frac{\log R(T)}{N}
   =\frac1N\log\max_{i\in S}R(F_i)+o(1).
\]
In fact, for each $\delta>0$ a loss of at least $\delta$ on
this scale eventually requires $|S|>\kappa_\delta D$ for some
$\kappa_\delta>0$ depending only on $\alpha,\delta$
(Theorem~\ref{thm:sparse}). We also obtain an exponent for
each individual $F_i$, including when $i/D$ tends to either endpoint.

Kaski and Micha{\l}ek \cite[Corollary~38]{KM} relate the asymptotic
rank problem to the largest rank of an invariant Specht tensor over
triples of partitions with a bounded number of rows. For three equal
two-row shapes, \cite[Theorem~1.1]{flag} bounds the rank of an
arbitrary combination in terms of its last nonzero index, using
a spectral point with a prescribed lower bound on matrix
multiplication for the lower estimate. Here we use the full
coefficient list. We need no bound on the spectral value of
matrix multiplication.

\paragraph{Two endpoints.}
A normalized spectral point $\phi$ assigns a nonnegative number
to each tensor. The maximum over such points is the asymptotic
rank. We recall the laws in Section~\ref{sec:matrix} and duality
in Section~\ref{sec:rankformula}.
For $p\in\mathbb P^1(\mathbb C)$ let $X_{p,i}^{N,t}$ be the
order-$i$ Taylor coefficient of
$V_{N,t}(u,v)=\sum_{j=0}^D u^{D-j}v^j F_j$ at $p$, in the
charts of Section~\ref{sec:jets}. For each $\phi$ we establish
the limit
\[
 b_\phi(\alpha,p,s)=
 \lim_{k/D\to s}\frac1N\log\max_{0\le i\le k}\phi(X_{p,i}^{N,t}),
 \qquad 0\le s\le1.
\]
The approximation is uniform over $p,k$. Each profile is
continuous, nondecreasing and concave in $s$, with a common
value $g_\phi$ at $s=1$
(Theorems~\ref{thm:profile} and~\ref{thm:concave}).
At $0=[1:0]$ the Taylor coefficients are the basis elements in
order, and at $\infty=[0:1]$ they occur in reverse order.
For $i/D\to s$, Theorem~\ref{thm:sparse} gives
\[
 \lim\frac{\log R(F_i)}N
 =L(s):=\sup_\phi\min\{b_\phi(\alpha,0,s),
                          b_\phi(\alpha,\infty,1-s)\}.
\]
Both entries of the minimum use the same $\phi$.

\paragraph{Arbitrary combinations.}
For $1\le a\le D$ take a nonzero form $G=\sum_{i=0}^a g_i u^{a-i}v^i$.
Call it an annihilator if
$\sum_{i=0}^a g_i c_{i+j}=0$ for every $0\le j\le D-a$.
Write $m_p(G)$ for the root multiplicity at $p$, including at
infinity. Our variational formula (Theorem~\ref{thm:variation}) is
\[
 \frac{\log R(T)}N=\mathcal E_D(c)+o(1),\qquad
 \mathcal E_D(c)=\sup_{\phi}\ \min_G\ \max_{p:G(p)=0}
 b_\phi\big(\alpha,p,m_p(G)/D\big).
\]
The density $\alpha$ is fixed. The error tends to zero uniformly
over nonzero lists, even when $\mathcal E_D(c)$ varies with size.
The sparse, individual and general formulas also hold for border
and asymptotic rank.
Each $\phi$ can choose its own recurrence. The minimum is attained
by Theorem~\ref{thm:threshold}. Restricting to algebraic roots
changes the supremum by $o(1)$, with cost $g_\phi$ if no such
recurrence exists (Theorem~\ref{thm:algebraic}). We make no such
claim for an individual $\phi$.

\paragraph{Two kinds of common data.}
Write $g=\sup_\phi g_\phi$. A fixed drop below $g$ constrains
all inputs at once. For $0<\epsilon<\delta\le g$, there are
finitely many algebraic centres and fractions $\sigma_p\ge0$ with
\[
  \sum_p\lfloor D\sigma_p\rfloor\le
   \big(1-(\delta-\epsilon)/g\big)D \qquad\text{for every } D .
\]
At each sufficiently large size the span of the first
$\lfloor D\sigma_p\rfloor$ Taylor coefficients at these centres,
taken together, contains
every nonzero form with normalized log rank at most $g-\delta$.
The centres and fractions work across sizes
(Corollary~\ref{cor:common} and Theorem~\ref{thm:algebraic}).

For fixed $D\ge1$ we can instead retain all thresholds at once.
At most $D+1$ spectral points determine $\mathcal E_D$ exactly
for every input. Its sublevel sets, with zero adjoined, form a
flag of complex subspaces defined over $\mathbb Q$
(Theorem~\ref{thm:flag}). The flag and points can depend on $D$.
The passage to actual tensor ranks still carries the uniform error.

\paragraph{Proof strategy.}
A recurrence encodes precisely a span of initial Taylor
coefficients. We bound the number of minimal recurrences with
few roots, then use valuations to recover bounds on individual
coefficients from restrictions to disjoint blocks. This gives
the finite inverse theorem. Figure~\ref{fig:strategy} shows
how we pass to the variational formula. For fixed $\phi$ and
$y<g_\phi$, a single window test, possibly of degree zero, decides
whether the cost is at most $y$. A sharp support bound then
reduces sparse inputs to the two endpoints. We finish with dense examples,
including reciprocal and Catalan coefficients truncated at any index.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small},
 stage/.style={draw=ink,align=center,minimum width=4.8cm,minimum height=.96cm}]
\node[stage] (a) at (0,1.8) {Finite inverse theorem\\Theorem~\ref{thm:finite}};
\node[stage] (b) at (5.8,1.8) {Uniform Taylor profiles\\Theorem~\ref{thm:profile}};
\node[stage] (c) at (0,0) {Formula at fixed $\phi$\\Theorem~\ref{thm:fixed}};
\node[stage] (d) at (5.8,0) {Finite spectral comparison\\Theorem~\ref{thm:net}};
\node[stage] (e) at (2.9,-1.8) {Rank formula\\Theorem~\ref{thm:variation}};
\draw[->,thick] (a)--(c);
\draw[->,thick] (b.south west)--(c.north east);
\draw[->,thick] (c.south)--(e.north west);
\draw[->,thick] (d.south)--(e.north east);
\end{tikzpicture}
\caption{Two uniform estimates have separate roles. Taylor profiles
control the errors for all centres at one spectral point. A finite
list of spectral points then suffices to approximate both sides
when taking the supremum.}
\label{fig:strategy}
\end{figure}

\section{From coefficients to binary forms}\label{sec:coordinates}

Fix $N\ge 3t\ge 0$ and put $D=\lfloor t/2\rfloor$.
In the harmonic model of $[N-t,t]$ an input is a complex function
$x$ on the $t$-subsets of $\{1,\ldots,N\}$ such that
$\sum_{i\notin B}x_{B\cup\{i\}}=0$ for every $(t-1)$-subset $B$.
When $t=0$ there is just one coordinate and no condition.
For $0\le j\le D$ write
\[
  F_j(x,y,w)=\sum x_{Z\cup A\cup B}\,y_{Z\cup B\cup C}\,w_{Z\cup C\cup A}.
\]
The sum runs over ordered, pairwise disjoint $Z,A,B,C$ with
$|Z|=t-2j$ and $|A|=|B|=|C|=j$.
These forms are a basis of the invariant trilinear forms
\cite[Proposition~2.3]{flag}. We require only their linear independence
to treat a given expansion $T=\sum_{j=0}^D c_j F_j$.

A single evaluation of the curve
\[
  V(u,v)=\sum_{j=0}^D u^{D-j}v^j F_j
\]
specifies all $D+1$ coefficients at once. To allow several centres
and higher orders of contact we use the initial Taylor coefficients at
each centre. We will test membership in such a span directly on the
list $c_0,\ldots,c_D$.

The finite recurrence of Lemma~\ref{lem:windows} has two useful consequences. First, even if all centres
move, only a bounded number of minimal tests are needed when both
the number of centres and the fraction of the available degree are
bounded, the latter strictly below one
(Theorem~\ref{thm:min}). Second, a differential identity for
truncated rising factorials reduces the test to a single root
multiplicity (Theorem~\ref{thm:truncated}).

Our main application asks for a converse to the restriction of an
invariant to disjoint blocks. If the original tensor has small
value under a normalized spectral point, all its block restrictions
do too. Can we deduce anything about the individual Taylor
coefficients on a smaller block? A restriction gives a sum of
products, where cancellation might conceal every large contribution.
Theorem~\ref{thm:finite} shows that one can control a whole list
of initial Taylor coefficients. The list can depend on the point
of the spectrum. Theorem~\ref{thm:window} localizes cancellation,
Theorem~\ref{thm:residue} selects roots from a fixed finite list,
and Lemma~\ref{lem:replace} converts valuation bounds back into
spectral bounds. Proposition~\ref{prop:blocks} identifies the
measurements needed for this argument on the harmonic model.

Write $S_k=\mathbb C[u,v]_k$ for the space of homogeneous polynomials
of degree $k$. Let $\ell\in S_D^*$ have
$\ell(u^{D-j}v^j)=c_j$. For $0\le k\le D$ a nonzero $G\in S_k$
is an \emph{annihilator} if $\ell(GQ)=0$ for every $Q\in S_{D-k}$.
We allow degree zero, which requires $\ell=0$.

\begin{lemma}\label{lem:windows}
For $G=\sum_{i=0}^k g_i u^{k-i}v^i$ the annihilation equations are
\begin{equation}\label{eq:windows}
 \sum_{i=0}^k g_i c_{i+j}=0 \qquad (0\le j\le D-k).
\end{equation}
If $D\ge1$, there is always a degree-$D$ annihilator.
\end{lemma}
\begin{proof}
Take $Q=u^{D-k-j}v^j$. These monomials form a basis, so the
tests are sufficient as well as necessary. For $k=D$ there is just
one test. If $c_0=0$ take $u^D$, and otherwise take
$c_0u^{D-1}v-c_1u^D$.
\end{proof}

Figure~\ref{fig:window} shows how to apply the tests, retaining
the entire window even if $g_0$ or $g_k$ vanishes.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.09cm,y=0.61cm]
 \foreach \x in {0,...,6} {\node at (\x,0) {$c_{\x}$};}
 \foreach \y/\j in {1/0,2/1,3/2,4/3} {
   \node[anchor=east] at (-.67,-\y) {$j=\j$};
   \draw[ink,rounded corners=2pt] (\j-.44,-\y-.42) rectangle (\j+3.44,-\y+.42);
   \foreach \i in {0,...,3} {\node at (\j+\i,-\y) {$g_{\i}$};}
 }
\end{tikzpicture}
\caption{The four tests for $D=6$ and $k=3$. Multiply each entry
in a box by the coefficient above its column and sum the products.
Only the first box meets $c_0$ and only the last meets $c_6$.}
\label{fig:window}
\end{figure}

For arbitrary coefficients there is an annihilator in every degree
$k$ with $D/2<k\le D$. Indeed, the linear map
$S_k\to S_{D-k}^*$ taking $G$ to $[Q\mapsto\ell(GQ)]$ has a larger
domain than codomain, since $k+1>D-k+1$.
\label{par:half}

\begin{proposition}\label{prop:central}
Let $n=\lfloor D/2\rfloor$ and let $c_n=1$ be the only nonzero coefficient.
For $0\le k\le D$ an annihilator of degree $k$ exists exactly when
$k>n$.
\end{proposition}
\begin{proof}
If $k\le n$, each $0\le i\le k$ admits the shift $j=n-i$ in
\eqref{eq:windows}. Its test gives $g_i=0$. For $k>n$, use
the dimension argument above.
\end{proof}

\section{Taylor coefficients at prescribed centres}\label{sec:jets}

For $p=[1:z]$, let $X_{p,i}=[w^i]V(1,z+w)$. At $p=\infty=[0:1]$
take $X_{\infty,i}=[w^i]V(w,1)$. Use the same conventions on $S_D$
to define the functionals $J_{p,i}$. For a finite set $S$ of
projective points and integers $l_p\ge0$, the family at these
centres consists of the orders $0\le i<l_p$ for each $p\in S$.

\begin{theorem}\label{thm:jets}
If $\sum_{p\in S}l_p\le D+1$, the corresponding $X_{p,i}$ are
independent. If $\sum_{p\in S}l_p\ge D+1$, they span every $T$.
For $0\ne G\in S_k$ with $k\le D$, write $m_p(G)$ for the multiplicity
at $p$. Then
\begin{equation}\label{eq:jet}
 \ell(G S_{D-k})=0
 \quad\Longleftrightarrow\quad
 T\in\operatorname{span}\{X_{p,i}:G(p)=0,\ 0\le i<m_p(G)\}.
\end{equation}
\end{theorem}

For $\ell\ne0$ and $k>0$, the dual statement in \eqref{eq:jet}
is the binary case of the apolarity lemma for points with
multiplicities \cite[Lemma~27]{BJMR}. We give a direct proof
using the dual monomial coordinates of \eqref{eq:windows}.

\begin{proof}
Represent $G$ by the pair $(k,g)$ with $g(x)=G(1,x)$.
At a finite point $[1:z]$ the multiplicity is the ordinary one
at $z$. At infinity it is $k-\deg g$. Thus the sum over all
projective points equals $k$.

For a nonzero $H\in S_D$, all the indicated $J_{p,i}(H)$ vanish
exactly when $m_p(H)\ge l_p$ at every centre. Indeed, at a finite
point this is divisibility of $H(1,z+w)$ by $w^{l_p}$.
At infinity the test reads the coefficients of $H(1,x)$
from degree $D$ downwards. Total length at least $D+1$ therefore
forces the common kernel to be zero, so the functionals span $S_D^*$.
At length $D+1$ they form a basis. Any shorter nonempty family extends
to one of this length by increasing a single $l_p$.

For the multiplicities of $G$, the finite conditions give
$g\mid H(1,x)$. The condition at infinity says precisely that the
quotient has degree at most $D-k$. Hence the common kernel is
$G S_{D-k}$. Its annihilator in $S_D^*$ is the span of the indicated
functionals. Finally the map
\[
  S_D^*\longrightarrow\operatorname{span}\{F_0,\ldots,F_D\},\qquad
  L\longmapsto \sum_{j=0}^D L(u^{D-j}v^j)F_j
\]
is injective by independence of the $F_j$. It takes $\ell$ to $T$
and $J_{p,i}$ to $X_{p,i}$, which gives the claims.
\end{proof}

\begin{proposition}\label{prop:frame}
At a fixed point $p$, replace the standard representative and direction
by any representative $a$ and any direction $b$ independent of $a$.
For $0\le k\le D$, the first $k+1$ coefficients of $V(a+wb)$ span the
same space as $X_{p,0},\ldots,X_{p,k}$. If $\phi$ is a normalized
spectral point, the maximum of $\phi$ on either list is at most $k+1$
times its maximum on the other. For $k=D$ the same bound holds for
the standard lists at any two points.
\end{proposition}
\begin{proof}
Write the pair $a,b$ in the standard frame $e,f$ as
$a=r e$, $b=s e+t' f$ with $r t'\ne0$.
Here $e=(1,z)$ and $f=(0,1)$ at $[1:z]$, and $e=(0,1)$
and $f=(1,0)$ at infinity. Homogeneity gives
\[
  V(a+wb)=\sum_{j=0}^D (r+sw)^{D-j}(t'w)^j X_{p,j}.
\]
Indeed, this is the binomial expansion on each monomial in the first
chart, and a reversal of the monomials in the second. The coefficient
of order $i$ involves only $j\le i$, with diagonal entry
$r^{D-i}(t')^i\ne0$. Solving in increasing order proves the span equality.

We use only the spectral point laws of subadditivity and
$\phi(\lambda U)\le\phi(U)$, in the form given in \cite{flag}.
Each member of either list is a sum of at most $k+1$ scalar multiples
of members of the other. At full length Theorem~\ref{thm:jets}
makes the two spans equal even at different points.
\end{proof}

\section{Common divisors}\label{sec:gcd}

Call an annihilator minimal if none of its proper homogeneous divisors
annihilates. We identify nonzero scalar multiples. A representative
is normalized by making its affine polynomial monic and retaining
the homogeneous degree.

\begin{lemma}\label{lem:gcd}
Let $A\in S_a$ and $B\in S_b$ be annihilators. Put $H=\gcd(A,B)$
and $e=\deg H$, counting the common multiplicity at infinity.
If $a+b\le D+1+e$, then $H$ is an annihilator.
\end{lemma}
\begin{proof}
Write $f=A(1,x)$, $h=B(1,x)$ and $g=\gcd(f,h)$. Interchange $A,B$
if necessary so that $\delta=b-\deg h\le a-\deg f$.
Then $H(1,x)=g$ up to scaling and $e=\deg g+\delta$.

For any polynomial $q$ of degree at most $D-e$, use B\'ezout's
identity to write $gq=fr+hs$. Reducing $r$ modulo $h/g$ and adjusting
$s$ preserves this equality. Now $r=0$ or
\[
  \deg r<\deg h-\deg g=b-e\le D-a+1.
\]
Also $hs=gq-fr$ has degree at most $D-\delta$, so $s=0$ or
$\deg s\le D-b$. Homogenizing the identity to degree $D$ puts
$H S_{D-e}$ inside $A S_{D-a}+B S_{D-b}$. Applying $\ell$ finishes
the proof.
\end{proof}

\begin{corollary}\label{cor:minimal}
Each annihilator has a minimal annihilating divisor.
There is at most one minimal annihilator of degree at most $(D+1)/2$,
up to scaling.
\end{corollary}
\begin{proof}
Choose an annihilating divisor of least degree. Its roots are among
the original roots, and its degree is positive if $\ell\ne0$.
For any two minimal annihilators in the indicated range,
Lemma~\ref{lem:gcd} gives a common annihilating divisor.
Minimality makes both proportional to this divisor.
\end{proof}

\begin{proposition}\label{prop:pure}
Assume $\ell\ne0$. For any finite set $\mathcal M_1$ of distinct normalized
minimal annihilators with a single projective root, we have
\[
 \sum_{G\in\mathcal M_1}(D-\deg G+1)\le D .
\]
In particular, for $0<\rho<1$, at most $\lfloor 1/\rho\rfloor$
such annihilators have degree at most $(1-\rho)D$.
If $1/\rho$ is nonintegral, this bound is attained for arbitrarily
large $D$.
\end{proposition}
\begin{proof}
Consider the polynomial
\[
 P(x)=\ell((xu+v)^D)=\sum_{i=0}^D\binom Di c_{D-i}x^i ,
\]
viewed as a form of degree $D$. Since $\ell\ne0$ this form is nonzero.
For $p=[1:z]$ let $L_p=v-zu$, and set $L_\infty=u$.
Put $p^*=[1:-z]$ for finite $p$ and $\infty^*=\infty$.
We claim that for $1\le k\le D$,
\[
  L_p^k\ \text{annihilates}\quad\Longleftrightarrow\quad
     m_{p^*}(P)\ge D-k+1 .
\]
For finite $p$ expand $P(-z+w)$. For $0\le i\le D-k$ the coefficient
of $w^i$ is $\binom Di\ell(u^i L_p^{D-i})$. After removing $L_p^k$,
the remaining monomials in $u,L_p$ form a basis of $S_{D-k}$.
At infinity the condition reads $c_0=\cdots=c_{D-k}=0$, as required.

Every divisor of a power of $L_p$ is proportional to a power of
$L_p$. Hence minimality is equivalent to equality in the order bound.
Distinct normalized minimal powers use different roots of $P$.
Summing their orders gives the first bound. If $k\le(1-\rho)D$,
each order is at least $\rho(D+1)$, proving the count.

Take $H=\lfloor1/\rho\rfloor$ with $H\rho<1$ and $D=Hq$. Choose
$H$ distinct complex numbers $z_j$ and prescribe
$P(x)=\prod_{j=1}^H(x+z_j)^q$ by coefficient comparison.
Then $c_0=1$ and each $(v-z_ju)^{D-q+1}$ is minimal.
For all sufficiently large $q$, the inequality $q(1-H\rho)\ge1$
puts all these powers in the required degree range.
\end{proof}

\section{A uniform bound for several roots}\label{sec:many}

One can still bound the number of minimal annihilators when the
roots are allowed to move and their number is bounded. The bound is
independent of the number of roots. Our size threshold depends on it.

\begin{theorem}\label{thm:min}
Fix $0<\rho<1$ and a positive integer $d$. There is a threshold depending
only on $\rho,d$ such that, for every $D$ above it and every $\ell$,
at most $\lfloor1/\rho\rfloor$ normalized minimal annihilators have
degree at most $(1-\rho)D$ and at most $d$ distinct projective roots.
For every integer $0\le r\le(1-\rho)D$, the sublist of degree
at most $r$ contains a divisor of each annihilator of degree
at most $r$ with at most $d$ distinct projective roots.
\end{theorem}

Proposition~\ref{prop:pure} shows sharpness for nonintegral $1/\rho$.
We prove the theorem by showing that in any oversized family, the
multiples of some subfamily span all multiples of its common divisor.
The proof needs two dimension estimates.

\begin{lemma}\label{lem:direct}
Let $C_i$ be nonzero binary forms of degrees $b_i\le j$, indexed by
at most $h$ indices, each with at most $e$ distinct projective roots.
Suppose that for each subset $I$ of size $q\ge2$,
\[
 \sum_{i\in I} b_i >
 (q-1)j+\deg\gcd_{i\in I} C_i+h^3e .
\]
Then the spaces $C_i S_{j-b_i}$ are in direct sum.
\end{lemma}
\begin{proof}
Otherwise, choose a relation $\sum_{i\in I}Y_i=0$ of minimal
nonempty support with $0\ne Y_i\in C_i S_{j-b_i}$. Omitting any one
term leaves $n=q-1$ independent vectors, since a dependence among
them could be absorbed into the $Y_i$ to shorten the relation.

In the chart $u=1$, form a determinant $W$ from these $n$
columns by applying $1,E,\ldots,E^{n-1}$ as rows, where
$E=x\,d/dx$. This Euler operator preserves the degree bound.
The determinant is nonzero. Indeed, whenever two columns have the
same degree, subtract a scalar multiple of one from the other to
cancel the leading term. Independence is preserved and the sum
of degrees decreases. Once the degrees are distinct, the coefficient
at their sum is the product of the leading coefficients times the
Vandermonde determinant in those degrees, up to sign. Changing
the omitted column changes $W$ at most by a sign, since the
omitted column is the negative sum of the others.

View $W$ as a form of degree $nj$. At a finite point row $r$ loses
at most $r$ orders of vanishing. At infinity the determinant loses
none, since its affine degree is at most the sum of the affine
degrees of its columns. At each root $p$ in the union of the root
sets, omit a column minimizing $m_p(C_i)$. Term by term in the determinant,
\[
  \sum_{i\in I}m_p(C_i)\le m_p(W)+m_p\bigl(\gcd_{i\in I}C_i\bigr)
                       +n(n-1)/2.
\]
Summing over at most $he$ points gives
$\sum_{i\in I} b_i\le nj+\deg\gcd_{i\in I} C_i+h^3e$,
a contradiction.
\end{proof}

\begin{lemma}\label{lem:growth}
Let $(A_i)$ be a nonempty finite family of nonzero binary forms
of degrees at most $j$, with no common nonconstant homogeneous divisor. For $l\ge j$
write $U_l=\sum_i A_i S_{l-\deg A_i}$. If $c\ge j$ and
$\operatorname{codim}_{S_j}U_j\le c-j$, then $U_c=S_c$.
\end{lemma}
\begin{proof}
In affine coordinates $U_l$ contains a polynomial of degree $l$
and has no common nonconstant divisor. Indeed, one generator has
no factor at infinity, and every affine generator belongs to $U_l$.

For any subspace $U$ of the polynomials of degree at most $l$ with
these two properties, $U+xU$ gains at least one dimension, by
multiplying a degree-$l$ polynomial by $x$. We claim that if $U$ is
proper the gain is at least two. Suppose the gain is one and put
$r=\dim U$. If $r=1$, its generator divides every member and hence is
constant, forcing $l=0$ and contradicting properness. Otherwise
$V=\{f\in U:xf\in U\}$ has dimension $r-1$ by the dimension formula.
It lies in degree at most $l-1$, and $V+xV\subseteq U$ has dimension
at least $r$ by using a member of $V$ of maximal degree. Thus
$U=V+xV$. It follows that $V$ reaches degree $l-1$ and has no common
nonconstant divisor. It too is proper and gains exactly one dimension,
contradicting descent on $l$.

Since $U_{l+1}$ contains $U_l+xU_l$, the codimension drops by at least
one at each step until it is zero, and stays zero thereafter.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:min}]
Suppose there are $h=\lfloor1/\rho\rfloor+1$ such distinct forms
$G_i$, and set $K=h^3(d+1)+1$, $L=3K$. Put $k_i=\deg G_i$,
$w_i=D-k_i-L$. As $h\rho>1$, for all sufficiently large $D$
the $w_i$ are positive and $\sum_i w_i>D$. These conditions depend
only on $\rho,d$.

\paragraph{Allocating dimensions.}\label{par:allocation}
For a nonempty subset $I$ let $m_I=\deg\gcd_{i\in I}G_i$.
Take an inclusion-minimal nonempty $J$ with
$\sum_{i\in J}w_i+m_J+L>D$. A singleton gives equality, so $|J|\ge2$.
Write $G=\gcd_{i\in J}G_i$, $A_i=G_i/G$ and $c=D-m_J>L$.
Choose integers $0\le a_i\le w_i$ summing to $c-L$, possible since
the sum of the capacities exceeds $c-L$. For every nonempty
$I\subseteq J$ we have
\begin{equation}\label{eq:allocation}
 \sum_{i\in I} a_i+\deg\gcd_{i\in I} A_i \le c-L .
\end{equation}
For $I=J$ this is equality. Otherwise use minimality of $J$
and $\deg\gcd_{i\in I} A_i=m_I-m_J$.

\paragraph{Adding one root per positive allocation.}
Take $j=c-2K$. For the indices with $a_i>0$, adjoin distinct
finite roots not used by any of the $A_i$, one per index. Write
$C_i=A_i L_i^{b_i-\deg A_i}$, where $L_i$ vanishes at the new root
and $b_i=j-a_i+1$. Then $b_i-\deg A_i=D-k_i-a_i+1-2K\ge K+1$.
On any subset $I$ of $q\ge2$ of these indices the gcd is unchanged.
By \eqref{eq:allocation},
\[
  \sum_{i\in I} b_i=q(j+1)-\sum_{i\in I}a_i
  \ge (q-1)j+\deg\gcd_{i\in I}C_i+K+q .
\]
Lemma~\ref{lem:direct} with $e=d+1$ gives a direct sum of dimension
$\sum_{i\in J}a_i=c-3K$ inside $U_j=\sum_{i\in J}A_i S_{j-\deg A_i}$. Thus $U_j$ has codimension at most $K+1$.
All $\deg A_i$ are at most $j$ and the $A_i$ have no common
nonconstant divisor. Since $c-j=2K\ge K+1$, Lemma~\ref{lem:growth}
gives $U_c=S_c$.

Multiplying by $G$ and applying $\ell$ shows that $G$ annihilates.
Minimality forces every $G_i$ in $J$ to be proportional to $G$,
contradicting distinctness. For the assertion about a smaller cutoff,
apply Corollary~\ref{cor:minimal} and note that taking a divisor
cannot introduce a new root.
\end{proof}

\section{Truncated ratios of rising factorials}\label{sec:rising}

Suppose $0\le J\le D$, $c_J\ne0$ and $c_i=0$ for $J<i\le D$.
Write $e$ for the order of $g(x)=G(1,x)$ at zero. If $e>J$,
then every test in \eqref{eq:windows} vanishes. Conversely, if
$G$ annihilates and $e\le J$, then
\begin{equation}\label{eq:width}
  k-e>D-J .
\end{equation}
Indeed, otherwise the shift $J-e$ would be available and its only
nonzero contribution would be $g_e c_J$. For the following family,
we can rule out this second case under a restriction on the number
of distinct roots.

Write $(a)_j=\prod_{i=0}^{j-1}(a+i)$, with $(a)_0=1$.
\begin{theorem}\label{thm:truncated}
Let $0\le J\le D$, and let $\lambda,a,b\in\mathbb C$ satisfy
$\lambda(a)_{J+1}(b)_J(b-a)_J\ne0$. Set
\[
 c_j=\lambda^j\frac{(a)_j}{(b)_j}\quad(0\le j\le J),
 \qquad c_j=0\quad(j>J).
\]
For $0\ne G\in S_k$ with $k\le D$, let $r$ count the distinct
roots of $g(x)=G(1,x)$ other than $0$ and $\lambda$.
If $D-k\ge2r+1$, the following conditions are equivalent.
\begin{enumerate}
\item $G$ annihilates.
\item The order of $g$ at zero exceeds $J$.
\item $T$ lies in the Taylor span on the right of \eqref{eq:jet}.
\end{enumerate}
\end{theorem}

The choices $(a,b,\lambda)=(1,2,1)$ and $(1/2,2,4)$ give
$1/(j+1)$ and $\binom{2j}{j}/(j+1)$ respectively through $J$.
Both satisfy the nonvanishing condition. The coefficients follow from
$c_0=1$ and $(j+b)c_{j+1}=\lambda(j+a)c_j$ for $j<J$.
Theorem~\ref{thm:support} will use the gap argument in the proof
below. The full criterion applies to dense lists in
Theorem~\ref{thm:risinglimit}.

\begin{proof}[Proof of Theorem~\ref{thm:truncated}]
It remains to prove that every annihilator in this range has order
greater than $J$ at zero. Suppose otherwise and take a counterexample
of least homogeneous degree $k$. Write $n=D-k$. In the chart $u=1$
extend $\ell$ by $\ell(x^j)=c_j$ in all degrees. Put $P=x(x-\lambda)$.
The coefficient recurrence, including the cutoff at $J$, gives
\begin{equation}\label{eq:differential}
 \ell\big(PF'+(bx-\lambda a)F\big)
   =-\lambda(a+J)c_J[x^J]F
 \qquad(F\in\mathbb C[x]).
\end{equation}
For $F=x^j$ the left side is
$(j+b)c_{j+1}-\lambda(j+a)c_j$. Only $j=J$ contributes.

Let $B$ be the product of the $r$ distinct factors $x-z$ corresponding
to the roots counted in the theorem. The polynomial $PBg'$ is a
multiple of $g$ with quotient of degree at most $r+1$, since a
derivative loses at most one order at each root.
Use $F=gBx^i$ in \eqref{eq:differential} for $0\le i<n-r$.
The expression on the left is $\ell$ applied to $g$ times a polynomial
of degree at most $n$, so it vanishes. The factor $\lambda(a+J)c_J$
is nonzero. Hence for $U=gB$ we have
\[
   [x^j]U=0 \qquad (0\le j\le J,\ j>J-n+r).
\]

To see why this gap forces a degree bound, set $A=(x-\lambda)B$.
It vanishes at every nonzero root of $U$, and $A(0)\ne0$.
Thus $AxU'=HU$ for a polynomial $H$ of degree at most $\deg A=r+1$.
At any nonzero coefficient of index $j$ preceded by $\deg A$ zeros,
comparison of coefficients gives $jA(0)=H(0)$, with negative indices
read as zero. This equality holds at the first nonzero coefficient,
so it cannot hold at a later index. Now $U$ starts by index $J$ and
$n-r\ge r+1$. No nonzero coefficient can follow the displayed gap.
We conclude that $\deg U+n-r\le J$, or
\begin{equation}\label{eq:degree}
  \deg g+n\le J.
\end{equation}

If $r>0$, apply \eqref{eq:differential} to $F=gQ$ with $\deg Q<n$.
The right side vanishes by \eqref{eq:degree}, and all the terms
containing $g$ without differentiation vanish by annihilation.
Thus $Pg'$ homogenized to degree $k+1$ annihilates.
Its order at infinity equals that of $G$, since
$\deg(Pg')=\deg g+1$. At every finite root other than $0,\lambda$
differentiation lowers the order by exactly one. At $0,\lambda$
the factor $P$ offsets the loss. The homogeneous gcd has degree
$k-r$, and $k+1+r\le D+1$.
Lemma~\ref{lem:gcd} gives an annihilator of strictly smaller degree,
with no increase in $r$ or in the order at zero. This contradicts
the choice of $k$.

If $r=0$ then $g$ is proportional to $x^e(x-\lambda)^h$ with
$e+h\le J$. In this case
\[
  \ell\big(x^e(x-\lambda)^h\big)=
   \lambda^e(-\lambda)^h\frac{(a)_e(b-a)_h}{(b)_{e+h}}\ne0 .
\]
The formula starts with $h=0$. For $h+1$ subtract $\lambda$ times
the expression for $(e,h)$ from that for $(e+1,h)$.
This contradicts the test with $Q=1$.
\end{proof}

\section{Large coefficients near a prescribed index}\label{sec:window}

We look for a coefficient of a power within a bounded distance of
the predicted index. Its value will be at least the predicted size.

Write $v$ multiplicatively for a valuation on a field of residue
characteristic zero, with values in a totally ordered commutative
group with zero. Thus $v(x+y)\le\max(v(x),v(y))$, and every nonzero
integer has value one.
\begin{theorem}\label{thm:window}
Let $P=\sum_{j=0}^d a_j z^j$ and $P^m=\sum_h C_h z^h$.
For $m\ge1$ choose indices $i_1,\ldots,i_m$ of nonzero
coefficients and put $H=\sum_b i_b$. Some $0\le h\le md$ satisfies
\[
   |h-H|\le d,\qquad v(C_h)\ge\prod_{b=1}^m v(a_{i_b}).
\]
If $v(a_j)<1$ for all $j\le\lfloor H/m\rfloor$ and $v(a_q)\ge1$
for some $q$, we can take $H\le h\le H+d$. No upper bound on the
later coefficients is needed.
\end{theorem}

With every $i_b=i$ the lower bound is $v(a_i)^m$ in a window
about $mi$. This also holds for $m=0$ by taking $h=0$.

\begin{proof}
At $H=m\deg P$ take $h=H$. Otherwise put $i=\lfloor H/m\rfloor$.
There are nonzero coefficients on both sides of the cut
$j\le i<q$, since $\min_b i_b\le i<\deg P$. We allow $a_i=0$.
Set $M=d!$ and give coefficient $j$ weight $v(a_j)^M t^j$, where
\[
 t=\max_{j\le i}\min_{q>i}
       \left(\frac{v(a_j)}{v(a_q)}\right)^{M/(q-j)}
\]
uses only nonzero coefficients. All exponents are integral.
For a pair $j,q$, the two weights agree at the indicated ratio
raised to $M/(q-j)$, and the right weight dominates above it.
Choose a maximizing $j$ and a minimizing $q$ for it.
The weight at $j$ is at least every right weight and equals that
at $q$. Every other left weight is bounded by some right weight.
Thus the extreme indices $l,r$ of maximum weight $A$ satisfy
$l\le i<r$, so $ml\le H\le mr$.

For products the maximum weights multiply, and their extreme
indices add. The valuation inequality gives the upper bound.
At each predicted extreme, exactly one product attains it in the
coefficient sum. Consequently $U=P^m$ has maximum weight $A^m$
with extremes $ml,mr$.

Let $h>ml$ attain this maximum. Some earlier maximizer lies at
distance at most $\deg P$. To see this, compare coefficients in
$PzU'=mzP'U$ at degree $l+h$ to obtain
\[
  \sum_{j+b=l+h}(b-mj)a_j C_b=0.
\]
The term at $(l,h)$ has weight $A^{m+1}$, since $h-ml$ is a unit.
Another term must attain the same weight. Its two indices must
both be maximizers, so $j>l$ and $h-\deg P\le b<h$.

We now have maximizing indices of $U$ bracketing $H$, with gap
at most $d$, allowing coincident endpoints. Take the right one
when $t\le1$ and the left one otherwise. In either case
\[
 v(C_h)^M t^h=A^m\ge t^H\prod_{b=1}^m v(a_{i_b})^M,
 \qquad t^h\le t^H .
\]
Cancel and compare $M$th powers. Under the additional hypotheses
a maximum on the left is impossible with $t>1$, proving the last
assertion.
\end{proof}

\section{How small measurements constrain a polynomial}\label{sec:residue}

We now turn the bound on the number of annihilators into a test
for small Taylor coefficients. The main point is to fix a short list
over $\mathbb C$ before introducing a valued field. The same list
will work for all the valuations in Section~\ref{sec:inverse}.

Let $K$ be an extension of $\mathbb C$ with a multiplicative valuation
$\nu$ trivial on $\mathbb C$. Write $\mathcal O$ for its valuation
ring and use a bar for reduction modulo its maximal ideal. For an
array of coefficients write $\nu$ for their maximum value. We
extend $\ell$ by linearity to coefficients in $K$. The standard
charts and $J_{p,i}$ of Section~\ref{sec:jets} apply in any degree.

\begin{theorem}\label{thm:residue}
Fix $0<\rho<1$ and $d\ge1$. Take $D$ sufficiently large for
Theorem~\ref{thm:min} and let $r=md\le (1-\rho)D$, $m\ge1$,
$r+d\le D+1$. Let $\mathcal M$ list the normalized minimal
annihilators of degree at most $r$ with at most $d$ distinct roots.
Suppose $f\in\mathcal O[u,v]_d$, $\nu(f)=1$, and for some $b<1$,
\begin{equation}\label{eq:measure}
 \nu\big(\ell(f^m Q)\big)\le b
 \qquad\text{for every monomial $Q$ of degree $D-r$.}
\end{equation}
Some $G\in\mathcal M$ divides $\bar f^m$. For every such $G$,
\begin{equation}\label{eq:low}
  \nu\big(J_{p,i}(f^m)\big)\le b
  \qquad (p\in\mathbb P^1(\mathbb C),\ 0\le i<m_p(G)).
\end{equation}
\end{theorem}

\begin{proof}
We use the following elementary specialization twice. Given a finite
set of elements of $\mathcal O$, adjoin them to $\mathbb C$, along
with the inverses of all listed elements of value one. In this
finitely generated algebra $A$ the elements of value less than one
form a proper ideal. A maximal ideal containing it gives a map
$A\to\mathbb C$ by the weak Nullstellensatz \cite{null}. The listed
units have nonzero image. Extend the map to a $\mathbb C$-linear
map $L:K\to\mathbb C$. We only use its multiplicativity on $A$.

First list the coefficients of $f$ and all the Taylor coefficients
of $f^m$ indexed in \eqref{eq:low} for every $G\in\mathcal M$.
The specialization $F=L(f)$ is nonzero, and $F^m$ is an
annihilator by \eqref{eq:measure}. It has at most $d$ distinct roots,
so some $G\in\mathcal M$ divides it. For this $G$ every listed
Taylor coefficient in \eqref{eq:low} maps to zero. Each therefore
has value less than one. Equivalently $G$ divides $\bar f^m$,
by testing its linear factors in their charts, including at infinity.
This argument also rules out an empty list.

Fix any such $G$, of degree $k$. Suppose some coefficient in \eqref{eq:low}
has value greater than $b$. Choose $\pi$ of maximal value among
the coefficients in \eqref{eq:low} and put $B=f^m/\pi$. Now list the coefficients
of $f$, the Taylor coefficients $J_{p,i}(B)$ for $i<m_p(G)$, and
the values $\ell(BQ)$ for the monomials in \eqref{eq:measure}.
They are integral, and the last group has values strictly less
than one. Use a new specialization and put
\[
 F=L(f),\qquad B_0=L(B).
\]
Then $F\ne0$ and $G\mid F^m$, since the relevant Taylor
coefficients of $f^m$ have value less than one. By linearity
$B_0$ is an annihilator, and one of its listed Taylor coefficients
equals one. This step allows the unlisted coefficients of $B$ to
lie outside $\mathcal O$.

At a root $p$ write $l=m_p(G)$, $e=m_p(F)$, $j=m_p(B_0)$.
We claim $e+j\ge l$. In the local variable $z$,
\[
 f\,zB'-m zf'B=0.
\]
The coefficients of degrees below $l$ involve only the listed
Taylor coefficients of $B$ and elements of the algebra generated
by the coefficients of $f$. The identity therefore holds in these
degrees for $F,B_0$. If $e+j<l$, the term of degree $e+j$ is the
product of their leading coefficients times $j-me\ne0$, since
$j<l\le me$. This proves the claim.

Summing the resulting bounds
$l-\min(l,j)\le e$ gives
$k-\deg\gcd(G,B_0)\le d$. Thus their least common multiple has
degree at most $r+d\le D+1$. By Lemma~\ref{lem:gcd} the gcd is an
annihilator. Minimality forces $G\mid B_0$, contrary to the listed
coefficient equal to one.
\end{proof}

\begin{corollary}\label{cor:residue}
Under the hypotheses of Theorem~\ref{thm:residue}, assume also
$d^2\le\rho D$. For a divisor $G$ obtained there and $l=m_p(G)$,
\[
  0\le i<dl/D\quad\Longrightarrow\quad
  \nu\big(J_{p,i}(f)\big)^m\le b.
\]
\end{corollary}
\begin{proof}
For $i=0$ use the constant term in \eqref{eq:low}.
For $i\ge1$ we have $l>D/d$, $mi<(1-\rho)l$, hence $mi+d<l$.
If $J_{p,i}(f)\ne0$, Theorem~\ref{thm:window} in this chart
supplies an index $h$ with $h\le mi+d$ and
$\nu(J_{p,i}(f))^m\le\nu(J_{p,h}(f^m))$. Apply \eqref{eq:low}.
\end{proof}

\section{Replacing one factor in a product}\label{sec:matrix}

A normalized spectral point $\phi$ on complex three-leg tensors
takes nonnegative values, vanishes at zero, and takes value $n$
on the diagonal tensor of size $n$. It is monotone under linear
maps on the three legs, additive on direct sums and multiplicative
on products $\boxtimes$ with corresponding legs grouped. We use
the resulting subadditivity on ordinary sums as in \cite{flag}.
Every nonzero tensor has value at least one, by restriction to
a nonzero entry. All logarithms below have base two.

Let $W$ have dimension $w\ge1$ with a chosen basis. Fix a linear map
from $W$ to a three-leg tensor space. On $W^{\otimes j}$ evaluate
$\phi$ after applying the map in each position and grouping
corresponding legs. This convention allows the images of basis
vectors to be dependent. Let $g$ be the $w\times w$
matrix of independent variables over $\mathbb C$, and put
$B=\mathbb C[g_{ij}]$. For $Z\in W^{\otimes j}$ write
$\|Z\|_\nu$ for the largest value of a coordinate of $g^{\otimes j}Z$
under a valuation $\nu$ of $\operatorname{Frac}(B)$ bounded by one
on $B$. Such a valuation is trivial on $\mathbb C$. The matrix $g$
acts on coefficient vectors in $W$. We never apply monotonicity of
$\phi$ to this action.

\begin{lemma}\label{lem:replace}
Take $m\ge1$, a finite family $B_\lambda\in W^{\otimes m}$
containing a nonzero member in the coefficient space, and
$Y_1,\ldots,Y_a\in W$ with nonzero tensor images, $a\ge1$. Suppose $\phi(B_\lambda)\le 2^M$ for all $\lambda$.
If every valuation as above satisfies
\begin{equation}\label{eq:criterion}
   \min_{1\le i\le a}\|Y_i\|_\nu^m
     \le \max_\lambda\|B_\lambda\|_\nu ,
\end{equation}
then $\min_i\log\phi(Y_i)\le M/m+a\log w$.
\end{lemma}

\begin{proof}
Write $A=\bigotimes_i Y_i^{\otimes m}$ and $L=am$.
Let $\mathcal S$ consist of all tensors obtained from $A$ by
replacing one group $Y_i^{\otimes m}$ by one $B_\lambda$.
Write $J\subseteq B$ for the ideal generated by the coordinates of
$g^{\otimes L}Z$, $Z\in\mathcal S$. It is nonzero by evaluating
at the identity. Under each valuation every coordinate $x$ of
$g^{\otimes L}A$ is bounded in value by a generator of $J$.
Indeed, take $i,\lambda$ and a coordinate realizing the comparison
in \eqref{eq:criterion} and keep all other factors unchanged.

For later use, the next three steps apply to any $A\in W^{\otimes L}$
with nonzero tensor image and any finite $\mathcal S\subset W^{\otimes L}$
containing a nonzero coefficient vector. They prove
\begin{equation}\label{eq:packet}
  \Big(\forall\nu,\ \|A\|_\nu\le\max_{Z\in\mathcal S}\|Z\|_\nu\Big)
  \quad\Longrightarrow\quad
  \phi(A)\le w^L\max_{Z\in\mathcal S}\phi(Z).
\end{equation}

\paragraph{From valuation bounds to a homogeneous span.}
For a new variable $T$, the element $xT$ is integral over the
Rees algebra $B[JT]$. A valuation of $\operatorname{Frac}(B[T])$
bounded by one on this algebra restricts to one of the valuations
used above. For the corresponding generator $y$ we obtain
$\nu(xT)\le\nu(yT)\le1$, so the valuative criterion for integrality
applies. Use the uniform loss for the normalization of a Rees
algebra and the homogeneous product decomposition from
\cite[Lemma~3.3 and Section~3.2]{uniform}. These give an integer $c\ge0$, independent
of $k$, such that any product of $k+c$ of the coordinates $x$
belongs to $J^k$. Indeed the product times $T^{k+c}$ is integral
over $B[JT]$, and the uniform loss drops the exponent by at most
$c$. Taking homogeneous degree $(k+c)L$, we get a linear
combination of products of $k$ generators of $J$ times monomials
of degree $cL$.

\paragraph{From coordinates to tensors.}
Put $n=(k+c)L$. Each remaining monomial is a coordinate of
$g^{\otimes cL}$ on a basis word. Thus every coordinate polynomial
of $g^{\otimes n} A^{\otimes(k+c)}$ lies in the span of the
coordinate polynomials of $g^{\otimes n}Z$ for $Z$ formed from
$k$ members of $\mathcal S$ and a basis word of length $cL$.

Let $U$ be the span of these $Z$ and all their permutations of
the $n$ positions. Take a projection $P$ onto a complement along
$U$, and put $H=\sum_{\sigma\in S_n}\sigma P\sigma^{-1}$.
The entries $H_{r,s}$ are constant on simultaneous permutation
orbits of row and column words. Pairs of words with the same counts of every letter pair lie in
one orbit, by matching positions of each type. These counts are the exponents in
$\prod_i g_{r_i s_i}$. Consequently a single linear functional on
polynomials sends each such monomial to $H_{r,s}$. Applied
coordinatewise it sends $g^{\otimes n}Z$ to $HZ=0$, so the span
inclusion gives $H A^{\otimes(k+c)}=0$. Since $H$ acts modulo
$U$ as $n!$ times the identity, $A^{\otimes(k+c)}\in U$.

\paragraph{Applying the spectral point.}
At most $w^n$ spanning tensors are needed by dimension.
Permutations of positions are invertible maps on the grouped legs.
With $p=\phi(A)$ and $q=\max_{Z\in\mathcal S}\phi(Z)$,
multiplicativity and subadditivity now give
\[
 p^{k+c}\le w^{(k+c)L} R q^k,
\]
where $R$ is the sum of the values on the basis words of length
$cL$. As $p>0$, this forces $p\le w^L q$ by taking arbitrarily
large $k$. Each replacement has value at most
$p\,2^M/\min_i\phi(Y_i)^m$. Cancel $p$ and take logarithms.
\end{proof}

\section{A finite inverse theorem for spectral values}\label{sec:inverse}

Let $X_0,\ldots,X_d$ be any independent three-leg tensors.
Set $W=\operatorname{span}\{X_0,\ldots,X_d\}$ and form the curve
\[
 P(u,v)=\sum_{j=0}^d u^{d-j}v^j X_j .
\]
In this section $X_{p,i}$ denotes its Taylor coefficients in the
standard charts. For $m\ge1$, $md\le D$ and $0\ne\ell\in S_D^*$,
the measurements
\[
 B_Q=\ell(P^{\otimes m}Q),\qquad Q=u^{D-md-q}v^q
 \quad(0\le q\le D-md)
\]
are tensors. On a word $j_1,\ldots,j_m$ the coefficient is
$c_{q+j_1+\cdots+j_m}$. Every sum between zero and $md$ occurs,
by choosing each next letter to be the minimum of $d$ and the
remaining total.
In particular some measurement has a nonzero coefficient. Dual
functionals on the span of the $X_i$ recover the coefficients
of each product word, so this measurement is nonzero.

\begin{theorem}\label{thm:finite}
Fix $0<\rho<1$ and $d\ge1$. For all sufficiently large $D$
depending only on $\rho,d$, assume $md\le(1-\rho)D$.
For any normalized spectral point $\phi$ put
\[
 M=\log\max_Q\phi(B_Q),\qquad
 B_*=\frac{M}{m}+\lfloor1/\rho\rfloor\log(d+1).
\]
Then at least one of the following conclusions holds.
\begin{enumerate}
\item For all $p$ and $0\le i\le d$, $\log\phi(X_{p,i})\le B_*$.
\item There is an annihilator $G$ of degree at most $md$ with at
most $d$ distinct roots such that
\[
 \log\phi(X_{p,i})\le B_*
 \qquad\text{whenever}\qquad 0\le i<d\,m_p(G)/D.
\]
\end{enumerate}
\end{theorem}

The first alternative is essential. For the middle coefficient
of degree $D=2n$, Proposition~\ref{prop:central} rules out the
second whenever $md\le n$.

\begin{proof}
Choose $D$ large enough for Theorem~\ref{thm:min} and
$d^2\le\rho D$. Thus $md+d\le D$. Suppose both conclusions fail.
We first fix a list of violating Taylor coefficients over $\mathbb C$.
For each valuation it will suffice to find one member of this
list satisfying \eqref{eq:criterion}. The member may depend on
the valuation.

For each member $G$ of the list $\mathcal M$ in
Theorem~\ref{thm:residue}, select a violating $Y_G=X_{p,i}$ from
the second conclusion. If $\mathcal M$ is empty, take a single
violation of the first conclusion. These are nonzero by independence.
The coefficient of order $i$ has entry one on $X_i$ in the finite
chart and on $X_{d-i}$ at infinity. We now have a fixed
list of $a$ nonzero tensors with $1\le a\le\lfloor1/\rho\rfloor$.
We check \eqref{eq:criterion} with candidates $B_Q$.

For each valuation $\nu$ choose a complex row $\xi$ such that
$\nu(\xi gY)\ge\|Y\|_\nu$ for every selected $Y$ and every $X_j$.
To see this, combine the rows of $g$ successively. For two
scalars $u,z$ in the valued field, at most one complex number
$\lambda$ can make $\nu(u+\lambda z)<\max(\nu(u),\nu(z))$.
Indeed, two such choices would give the same strict bound for
their difference, forcing first $\nu(z)$ and then $\nu(u)$
below the maximum. Avoid the finitely many excluded scalars at
each step.

Use the basis $X_0,\ldots,X_d$ of $W$. The generic matrix $g$ is
invertible over its fraction field, so each column has a nonzero
entry. The chosen row preserves the largest coordinate value of
every column. Thus $\xi g\ne0$. Let $\tau$ be an entry of
$\xi g$ of largest value. Put
$f=\xi g P/\tau$, so $\nu(f)=1$, and set
\[
 b=\max_Q \nu\big(\ell(f^m Q)\big).
\]
Contracting $g^{\otimes m}B_Q$ by $\xi^{\otimes m}$ shows that
$b\,\nu(\tau)^m\le\max_Q\|B_Q\|_\nu$.
If $b\ge1$, every selected $Y=X_{p,i}$ satisfies
$\nu(J_{p,i}(f))\le1\le b$. If $b<1$, Theorem~\ref{thm:residue}
gives a member $G$ of $\mathcal M$, and Corollary~\ref{cor:residue}
gives $\nu(J_{p,i}(f))^m\le b$ for its selected $Y_G$.
In both cases some selected tensor satisfies
\[
 \|Y\|_\nu^m\le\nu(\tau)^m\nu(J_{p,i}(f))^m
     \le\max_Q\|B_Q\|_\nu .
\]
The tensor can depend on the valuation. The list cannot.
Lemma~\ref{lem:replace} yields a member of the list of logarithmic
value at most $B_*$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:transfer}
Let $X_0,\ldots,X_d$ now be arbitrary tensors in a common format.
Put $C_h=[z^h](\sum_i z^i X_i)^{\otimes m}$ for $m\ge1$.
Choose indices $i_1,\ldots,i_m$ with $X_{i_b}\ne0$, and write
$H=\sum_b i_b$. Then
\begin{equation}\label{eq:transfer}
 \sum_{b=1}^m\log\phi(X_{i_b})-m\log(d+1)
 \le \log\max_{\substack{0\le h\le md\\|h-H|\le d}}\phi(C_h).
\end{equation}
The maximum is positive. Only the selected tensors need to be nonzero.
\end{proposition}
\begin{proof}
Take $W$ with basis $e_0,\ldots,e_d$ mapping to the $X_i$.
Apply \eqref{eq:packet} to the word $A=e_{i_1}\otimes\cdots\otimes e_{i_m}$
and to the coefficients of $(\sum_i z^i e_i)^{\otimes m}$ in the
indicated window. The coefficient at $H$ has coordinate one along the word $A$.
For each valuation choose a single row $\xi$ preserving the
largest coordinate value of every $ge_i$, as in the proof of
Theorem~\ref{thm:finite}. Apply Theorem~\ref{thm:window} to
$\sum_i z^i\xi ge_i$. A coefficient of its $m$th power in the
window has value at least $\prod_b\|e_{i_b}\|_\nu=\|A\|_\nu$.
This coefficient is the contraction by $\xi^{\otimes m}$ of the
corresponding coefficient after applying $g^{\otimes m}$, so
its value is bounded by the latter's largest coordinate value.
This proves the hypothesis of \eqref{eq:packet}. The image of
$A$ has positive value $\prod_b\phi(X_{i_b})$, giving both claims.
\end{proof}

\section{Harmonic blocks}\label{sec:blocks}

We return to $V_{N,t}=V$ from Section~\ref{sec:coordinates}.
To compare sizes, split the ground set into blocks and multiply
the input functions on their separate blocks. Set all coordinates
with incorrect block sizes to zero. A completion term can be nonzero only when precisely one block
is deficient by one. Summing over that block gives zero, so the
result is harmonic \cite{flag}.

The harmonic equations and intersection sums also define $V_{n,r}$
on auxiliary blocks outside the range $3r\le n$. The product
identity below uses only these formulas. In Section~\ref{sec:profile}
we will use it on a block with $(n,r)=(4,2)$.

\begin{lemma}\label{lem:join}
For a split into $(n_1,t_1)$ and $(n_2,t_2)$ the grouped tensor
restriction takes the form
\[
 V_{n_1+n_2,t_1+t_2}(u,v)
 \longmapsto u^\delta V_{n_1,t_1}(u,v)\boxtimes V_{n_2,t_2}(u,v),
 \qquad \delta=(t_1\bmod 2)(t_2\bmod 2).
\]
For a remaining block $(r,s)$ with $r\ge3s$ and
$e=\lfloor s/2\rfloor$, every monomial $u^{e-j}v^j$ can be
obtained from $V_{r,s}$ by evaluating at a single triple of inputs.
\end{lemma}
\begin{proof}
In each block the equal sizes of the three input subsets force
the three pairwise-only intersections to have equal sizes.
Those sizes add between blocks, so the $F_j$ combine by convolution.
The difference
$\lfloor(t_1+t_2)/2\rfloor-\lfloor t_1/2\rfloor-\lfloor t_2/2\rfloor$
equals $\delta$.

For the second claim use the degree-$2j$ construction on $6j$
positions from \cite[Proposition~2.3]{flag}. For each of its $3j$
pairs, halve the vector on one of the two participating legs.
Only $F_j$ survives and its value is now one. On each of $s-2j$ disjoint triples take $(1,1,-2)$
in all three legs, of degree one. The only value is $F_0=-6$.
Pad with degree zero and rescale one leg by $(-6)^{-(s-2j)}$.
The restriction formula gives the asserted monomial.
\end{proof}

\begin{proposition}\label{prop:blocks}
Let $N=mn+r$, $t=2md+s$, $n\ge6d$ and $r\ge3s$. Put
$e=\lfloor s/2\rfloor$. For $P=V_{n,2d}$ the measurements of
Section~\ref{sec:inverse} satisfy
\[
 \phi(B_Q)\le\phi(T),\qquad T=\sum_{j=0}^D c_jF_j^{N,t}.
\]
Fix $p$, write $X_{p,i}^{n,2d}$ for the small-block Taylor
coefficients, and put
$C_h=[z^h](\sum_i z^i X_{p,i}^{n,2d})^{\otimes m}$.
Then for $h\ge0$, $0\le j\le e$,
\begin{equation}\label{eq:blocks}
 \phi(C_h)\le(e+1)\phi(X_{p,h+j}^{N,t}),\qquad
 \phi(X_{p,0}^{n,2d})^m\le \phi(X_{p,0}^{N,t}).
\end{equation}
\end{proposition}
\begin{proof}
Join $m$ even blocks and the remainder. There is no extra power
of $u$. On the remainder choose the triple giving $Q$ and apply
$\ell$ to obtain the first bound by monotonicity. In the local
variable a polynomial of degree at most $e$ is the sum of at most
$e+1$ specialized monomials with complex coefficients, by the
inverse chart change. Choose $z^j$ in this manner and extract the
coefficient of $z^{h+j}$ to obtain $C_h$. Subadditivity gives the
factor $e+1$. For order zero it suffices to take $u^e$ at finite
points and $v^e$ at infinity, by their values at the chosen
representatives. This needs only one contraction.
\end{proof}

\paragraph{A binary extension.}\label{par:binary}
Identify subsets with binary words and extend harmonic functions
by zero off the required weight. Let $E$ be this embedding and
choose a linear left inverse. Averaging its conjugates over $S_N$
gives an equivariant left inverse $P$. On each leg precompose
$T$ with $P$, obtaining a simultaneously permutation-invariant
array on three binary words. Indeed each $F_j$ is invariant, and
$P$ intertwines the permutations. Restriction along $E$ on all
three legs recovers $T$. Both ordinary tensor rank and $\phi$
agree on the array and the original form, since each direction
uses only linear substitutions. For rank each substitution acts
on the individual factors of a rank-one decomposition.

\section{The limit for a positive fraction of the Taylor coefficients}\label{sec:profile}

Fix $\phi$ and $0<\alpha\le1/3$. All limits below run over
$N\to\infty$, $N\ge 3t$, $t/N\to\alpha$. Put
\[
 H_p(N,t,k)=\log\max_{0\le i\le k}\phi(X_{p,i}^{N,t}),
 \qquad A_p(n,d,i)=\log\phi(X_{p,i}^{n,2d}).
\]
These logarithms lie between zero and the number of positions.
Indeed, the relevant Taylor coefficients are nonzero. For the
upper bound use the flag description in \cite[Proposition~2.3]{flag}.
The span through $F_k$ is generated by sums of cubes of the linear
forms $x\mapsto\sum_{B\subseteq S,\ |B|=t}x_B$, grouped according to
$|S|=t,\ldots,t+k$. A member of this span therefore uses at most
$\sum_{j=0}^k\binom N{t+j}\le2^N$ rank-one terms.

\paragraph{Finite blocks.}
For $0\le s\le1$, call $n,d,i,x$ admissible if $d\ge1$, $n\ge6d$,
$0\le i\le d$, $x>0$ and
\begin{equation}\label{eq:capacity}
  xd\le\alpha/2,\qquad x(n-6d)\le1-3\alpha,\qquad xi\le s\alpha/2.
\end{equation}
The variables $n,d,i$ are integers. Here $x$ represents the number
of copies of a fixed block per position. Equivalently the largest
allowed $x$ is the minimum of $\alpha/(2d)$,
$(1-3\alpha)/(n-6d)$ and $s\alpha/(2i)$, omitting ratios with zero
denominator and discarding blocks with zero minimum. In particular
$xn\le1$, and $\alpha=1/3$ requires $n=6d$.

Put $f_s(d)=\log(d+1)$ for $s>0$ and $f_0(d)=0$. Define
\begin{equation}\label{eq:blockformula}
 b_\phi(\alpha,p,s)=\sup\big(\{0\}\cup
 \{x(A_p(n,d,i)-f_s(d)): n,d,i,x\text{ admissible}\}\big).
\end{equation}
Write $b_p(s)$ when $\phi,\alpha$ are understood. The function
takes values in $[0,1]$. At $s=0$ only $i=0$ can occur.

\begin{proposition}\label{prop:positive}
If $0\le k\le D$ and $k/D\to s>0$, then
$H_p(N,t,k)/N\to b_p(s)$. When $k=0$ the same assertion with
$s=0$ holds on the even-$t$ sequences that satisfy $N=3t$
eventually if $\alpha=1/3$.
\end{proposition}
\begin{proof}
Fix an admissible block, choose $0<y<x$ and use $m=\lfloor yN\rfloor$
copies. Eventually $D-md\ge2d$ and $N-3t\ge m(n-6d)$. The latter
condition is automatic if $n=6d$. When $s>0$, eventually $k\ge mi+d$,
including when $i=0$. The remaining block meets the size condition of
Proposition~\ref{prop:blocks}. Apply \eqref{eq:transfer} to the
independent local coefficients of the small block. For the resulting
$h$ we have $0\le mi+d-h\le2d$, so \eqref{eq:blocks} with
$j=mi+d-h$ gives
\[
 H_p(N,t,k)\ge m\big(A_p(n,d,i)-\log(d+1)\big)-\log(D+1).
\]
When $s=0$, the second bound in \eqref{eq:blocks} gives the lower
bound $m A_p(n,d,0)$ even for arbitrary $k$. Divide by $N$ and let
$y$ increase to $x$. This proves the lower bound in all cases.

For the upper bound first take even $t$, requiring $N=3t$ eventually
if $\alpha=1/3$.
Use the size itself as a block, with $n=N$, $d=D$ and a maximizing
$i\le k$. For any fixed $0<y<1$, $x=y/N$ satisfies
\eqref{eq:capacity} eventually. For the second constraint this uses
$N-6D=0$ on the limiting face, and for the last one we use $k=0$
if $s=0$. Thus
$y(H_p(N,t,k)-\log(D+1))/N\le b_p(s)$.
Let $y$ increase to one.

It remains to pass from general sizes to these even sequences
for $s>0$. For odd $t$ append a $(3,1)$ block, yielding a
restriction from $V_{N+3,t+1}$ to a nonzero multiple of
$uV_{N,t}$. For $\alpha=1/3$ also pad with at most one empty
position so that the excess of positions over three times the new
degree equals $2l$. Here $l=o(N)$. Append $l$ copies of $(4,2)$.
On each copy put weight $-2$ on the edges $14,23$ and weight
$1$ on the other four edges, in all three legs. The incident
weights sum to zero. Direct substitution gives $F_0=-12$ and
$F_1=-48$. Thus this step contributes a nonzero multiple of
$(u+4v)^l$, while reducing the excess to zero.

Each factor is a local unit except at its own root.
Multiplication by a polynomial of local order $j$ recovers the
first $k+1$ original coefficients from the first $k+j+1$
product coefficients by triangular substitution. In our two steps
the total shift is at most $1+l$, and the two sums in the substitutions
cost at most $2\log N$ in the logarithm for large $N$.
The new size divided by $N$ tends to one and the new relative
order still tends to $s$. Apply the even upper bound.
\end{proof}

\section{Evaluations and short initial segments}\label{sec:endpoint}

For $k=0$ the preceding upper comparison has no shift away from
$\infty$ and $p_W=[-4:1]$. At those two points a shift would
require control over a vanishing fraction of the orders. We first
compare evaluations directly.

\begin{lemma}\label{lem:boundary}
If $3t\le N\le3a$, then
\[
 H_{p_W}(N,t,0)\le H_{p_W}\big(3(2a-t),2a-t,0\big).
\]
\end{lemma}
\begin{proof}
Let $W_{N,t}(x,y,z)$ sum $x_A y_B z_C$ over ordered triples
$(A,B,C)$ of pairwise disjoint $t$-sets.
Then
\begin{equation}\label{eq:disjoint}
 W_{N,t}=\sum_j(-1)^j2^{t-2j}F_j
    =2^t(-4)^{-D} V_{N,t}(-4,1).
\end{equation}
For the first identity consider the generating polynomial over
subsets $S$, weighting by $X^{|S|}$ the product of the three
subset sums on $S$ from Section~\ref{sec:profile}. Expanding it
by unions and by harmonicity as in \cite[equation (4) and the proof of (21)]{flag} and cancelling the
common factor $(1+X)^{N-3t}$ gives
\[
 \sum_{A,B,C} x_A y_B z_C X^{q}(1+X)^{3t-q}
   =\sum_j F_j(x,y,z) (1-X)^{t-2j}X^{t+j},
 \qquad q=|A\cup B\cup C|.
\]
Here the sets on the left have size $t$ without disjointness
assumed. Evaluating at $-1$ after cancellation proves
\eqref{eq:disjoint} throughout the stable range.

Pad with empty positions to $3a$ and put $l=a-t$.
We specialize the harmonic lift of \cite[Lemma~2.1 and equation (22)]{flag}. Write $U$ for
the raising operator that sums over immediate subsets, and
$\partial$ for its lowering counterpart. For a harmonic vector
$x$ of degree $q$ on $n$ positions with $2q\le n$,
$\partial U^j x=j(n-2q-j+1)U^{j-1}x$ for $j\ge1$.
For $x$ of degree $t$ on $3a$ positions and $y$ of degree $l$
on $3l$ positions, both harmonic, take
\[
 \sum_{j=0}^l b_j U^{l-j}x\otimes U^j y,\qquad
 b_0=1,\qquad
 b_{j+1}=-b_j\frac{(l-j)(3a-2t-l+j+1)}{(j+1)(l-j)}
 \quad(0\le j<l).
\]
The adjacent terms cancel under lowering. The lift has degree
$a+l$ on $3(a+l)$ positions. In a disjoint triple of that size
the auxiliary block can supply only $3l$ positions, so all three
indices $j$ must be zero. In the main block the three original
sets leave $3l$ positions to distribute, $l$ per leg. Including the
orders of raising gives the factor $(3l)!$. The auxiliary
inputs can be chosen with evaluation $(-12)^l$ by using
$(1,1,-2)$ on each triple of positions. This yields a nonzero
multiple of $W_{N,t}$ by restriction, as required.
\end{proof}

For even $t$ at $\alpha=1/3$ use $a=\lceil N/3\rceil$.
The new degree $2a-t$ is still even and the change in size is
$o(N)$. Odd degree can first be padded by $(3,1)$ since $u$
does not vanish at $p_W$. In the interior there is no need for
the four-position blocks. This proves convergence of the
evaluations at $p_W$.

\paragraph{Marking the common intersection.}
For $p\ne p_0=[1:0]$, put
\[
 P_t(q,w)=\sum_i q^{t-2i}w^i F_i^{N,t}
          =q^{t\bmod 2}V_{N,t}(q^2,w).
\]
Given a $j$-set $S$, put $x^S_B=x_{S\cup B}$ if $B\cap S$ is
empty and zero otherwise. The function $x^S$ is harmonic of degree
$t-j$ on the same $N$ positions. Indeed the completion sum is
either zero termwise or a completion sum for $x$.
For $j\le t$,
\begin{equation}\label{eq:marks}
 [z^j]P_t(q+z,w)(x,y,v)
 =\sum_{|S|=j}P_{t-j}(q,w)(x^S,y^S,v^S).
\end{equation}
In the term of index $i$ the $j$ marked elements can be selected
from the triple intersection in $\binom{t-2i}{j}$ ways.

At $p=[1:w]$ with $w\ne0$ use $q=1$. In the expression
$(1+z)^t V_{N,t}(1,w/(1+z)^2)$, the change of local variable
$w/(1+z)^2-w$ starts with $-2wz$. Therefore the coefficients
through order $k$ span the original initial segment, by a triangular
change with diagonal $(-2w)^i$. At infinity use $q=0,w=1$.
Order $i$ there is exactly order $j=2i+(t\bmod 2)$ on the left
of \eqref{eq:marks}. Now $t-j$ is even. In particular the odd
degree evaluation at infinity is controlled by the even degree
one with $j=1$.

Subadditivity and a maximizing order on the right yield, for
some $0\le j\le\min(2k+1,t)$,
\[
 H_p(N,t,k)\le \log(k+1)+\log\binom Nj+H_p(N,t-j,0),
\]
with $t-j$ even at infinity. When $k=o(D)$, $j/N\to0$.
The entropy bound for the binomial coefficient gives
$\log\binom Nj=o(N)$. The remaining density tends to $\alpha$,
so the evaluations already treated give the upper bound $b_p(0)$.
The lower bound follows from the first paragraph of the proof of Proposition~\ref{prop:positive}.

\paragraph{The origin.}\label{par:origin}
Write $h_2$ for binary entropy in bits. For $p=p_0$ we have
$X_{p_0,i}^{N,t}=F_i^{N,t}$. The flag bound gives
\[
 \phi(F_0)\le 2^{H_{p_0}(N,t,k)}
 \le \sum_{j=0}^k\binom N{t+j}\le 2^{N h_2((t+k)/N)} ,
\]
since $t+k\le N/2$. For the reverse estimate use the common
pivots of \cite[Lemma~5.1]{flag}, applicable since $20t\le7N$.
They give $a\ge\binom Nt/25$ forward and reverse harmonic vectors
$U_i,V_i$ with distinct integer labels $f(i)$. The entry
$F_0(U_i,V_j,U_l)$ can be nonzero only when
$f(i),f(l)\le f(j)$, and equals one for $i=j=l$.
Apply the weights $-f(i),2f(j),-f(l)$ as exponents of a parameter.
The resulting array is polynomial with constant coefficient the
diagonal of size $a$. The polynomial restriction argument of
\cite[Section~3]{flag} gives $a\le\phi(F_0)$. Indeed, on the
$b$th tensor power interpolation at nonzero parameters takes at
most $1+bL$ terms for original degree $L$, a factor
whose $b$th root tends to one.
Thus when $k=o(D)$, the normalized logarithm tends to
$h_2(\alpha)$ by the binomial entropy estimates. Comparing with
the even sequences at $k=0$ gives $b_{p_0}(0)=h_2(\alpha)$.

\begin{theorem}\label{thm:profile}
For every fixed $\phi$ the limit of $H_p(N,t,k)/N$ whenever
$k/D\to s\in[0,1]$ is $b_p(s)$ from \eqref{eq:blockformula}.
Each $b_p$ is continuous and nondecreasing. The value
$g_\phi=b_p(1)$ is independent of $p$. For every $y<g_\phi$
there are only finitely many $p$ with $b_p(0)\le y$.
Moreover
\begin{equation}\label{eq:uniform}
 \sup_{p,\ 0\le k\le D}
 \left|\frac{H_p(N,t,k)}N-b_p(k/D)\right|\longrightarrow0 .
\end{equation}
The continuity in $s$ is uniform over $p$.
\end{theorem}
\begin{proof}
We have proved convergence along every indicated sequence.
Monotonicity follows by taking the two orders on a common
sequence. For continuity, given $s_j\to s$, approximate each
$b_p(s_j)$ on an even sequence to within $1/j$, choosing sizes
at least $j$, with densities within $1/j$ of $\alpha$ and
relative orders within $1/j$ of $s_j$. The diagonal sequence
converges to $b_p(s)$. At a fixed $p$, failure of uniformity in
$k$ would produce a counterexample with $k/D$ convergent by
compactness. At $k=D$ Proposition~\ref{prop:frame} makes the
difference of logarithms for any two centres at most $\log(D+1)$.
This proves the common endpoint and a uniform upper bound
$g_\phi+o(1)$ for all normalized logarithms.

For $0\le y<g_\phi$ choose an admissible block at $s=1$ with
$x(A_p(n,d,i)-\log(d+1))>y$. At most $d$ points $q$ have
\[
 A_q(n,d,0)<A_p(n,d,i)-\log(d+1).
\]
Indeed, evaluations at any $d+1$ distinct points span the small
block by Theorem~\ref{thm:jets}. Outside this finite set the same
$x$ is admissible at $s=0$ with index zero and gives $b_q(0)>y$.
Repeat the block at a rate just below $x$ still giving a strict
bound above $y$. The evaluation inequality \eqref{eq:blocks}
gives $H_q(N,t,0)/N>y$ eventually, uniformly outside the set.
Negative $y$ needs no exception. Taking $y$ arbitrarily close to
$g_\phi$ proves \eqref{eq:uniform} since the remaining set is finite.
It also proves uniform continuity in $s$ because the entire
oscillation outside the set is at most $g_\phi-y$. No continuity
in the projective point is needed.
\end{proof}

The same limit and uniform estimate hold for any choices of local
frames. By Proposition~\ref{prop:frame}, a change of frame alters
the normalized logarithm by at most $\log(k+1)/N$.

\paragraph{Mixing two orders.}
The window estimate also compares initial segments taken at
different fractions of the same block. This is where allowing
a mixed word in \eqref{eq:transfer} matters.

\begin{theorem}\label{thm:concave}
For each $\alpha,\phi,p$ the profile $b_p$ is concave on $[0,1]$.
If $\tau_p=\min\{s\in[0,1]:b_p(s)=g_\phi\}$, then $b_p$
increases strictly on $[0,\tau_p]$ and equals $g_\phi$ thereafter.
\end{theorem}
\begin{proof}
On a block $(n,2d)$ with $n\ge6d$ pick orders attaining the
maxima through $k$ and $l$, where $0\le k,l\le d$.
Use the first order $a$ times and the second $m-a$ times in
Proposition~\ref{prop:transfer}, where $m\ge1$, $0\le a\le m$.
Each index in the resulting window is at most
$K=ak+(m-a)l+d\le(m+1)d$.
Join the $m$ copies with one more block $(n,2d)$ as remainder.
Taking $j=0$ in \eqref{eq:blocks} costs another factor $d+1$, so
\[
 \begin{aligned}
 H_p((m+1)n,2(m+1)d,K)
 &\ge aH_p(n,2d,k)+(m-a)H_p(n,2d,l)\\
 &\quad -(m+1)\log(d+1).
 \end{aligned}
\]
For $s,t',\theta\in[0,1]$ take $n$ a growing multiple of six,
$d=\lfloor\alpha n/2\rfloor$, $m=d$, $a=\lfloor m\theta\rfloor$,
$k=\lfloor ds\rfloor$, $l=\lfloor dt'\rfloor$. Both densities
tend to $\alpha$ and $K/((m+1)d)\to\theta s+(1-\theta)t'$.
Divide by $(m+1)n$ and use Theorem~\ref{thm:profile}. The loss
$\log(d+1)/n$ vanishes, proving concavity. A constant interval
would force all later secant slopes to be nonpositive, hence zero.
Continuity and monotonicity give the assertion about $\tau_p$.
\end{proof}

\section{Optimizing at one spectral point}\label{sec:fixed}

For $D\ge1$ let $G$ run over the positive-degree annihilators of
$\ell$ of degree at most $D$, and write
\begin{equation}\label{eq:cost}
 E_{\phi,D}(\ell)
  =\inf_G \max_{p:G(p)=0} b_\phi\big(\alpha,p,m_p(G)/D\big).
\end{equation}
The candidate set is nonempty by Lemma~\ref{lem:windows}. We
keep the dependence on the fixed density implicit in $E$.

\begin{theorem}\label{thm:fixed}
For each fixed $\phi$,
\[
 a_N(T):=\frac{\log\phi(T)}N=E_{\phi,D}(\ell)+o(1)
\]
uniformly over all nonzero coefficient lists.
\end{theorem}
\begin{proof}
For any annihilator $G$, \eqref{eq:jet} uses at most $D$ terms.
At each root the largest order used is $m_p(G)-1$. By monotonicity
of the profile and the uniform convergence in Theorem~\ref{thm:profile},
\[
 a_N(T)\le\frac{\log D}N+
   \max_{p:G(p)=0}b_p(m_p(G)/D)+o(1),
\]
with an error independent of $T,G$. Take the infimum.

For the reverse inequality fix $\epsilon>0$ and set
$\rho=\epsilon/(6(1+\epsilon))$. Then $3\rho<1$ and
$(1+\epsilon)(1-3\rho)>1$. Take a large even-degree block
$(n,2d)$ of density close to $\alpha$, on the face $n=6d$ if
$\alpha=1/3$. Make the following choices before taking the ambient
size large.
\begin{itemize}
\item The constraints \eqref{eq:capacity} hold for $s=1$, $i=0$,
$x=(1-\rho)/n$. This is possible since $2d/n\to\alpha$, with
the second constraint automatic on the face.
\item The uniform error in Theorem~\ref{thm:profile} for this block
is below $\epsilon$. Whenever $|s-s'|\le 1/d$ in $[0,1]$,
$|b_p(s)-b_p(s')|<\epsilon$ for all $p$.
\item $\lfloor1/\rho\rfloor\log(d+1)/n<\epsilon$.
\end{itemize}
For large $N$ use $m=\lfloor(1-3\rho)N/n\rfloor$.
The strict slack between $1-3\rho$ and $1-\rho$ gives
$md\le(1-\rho)D$, since $(1-3\rho)/(1-\rho)<1-\rho$.
It also gives $m(n-6d)\le N-3t$, automatically if $n=6d$.
Finally $N<(1+\epsilon)mn$.

Apply Theorem~\ref{thm:finite} with $P=V_{n,2d}$.
By Proposition~\ref{prop:blocks}, $M\le\log\phi(T)$.
If the second conclusion of Theorem~\ref{thm:finite} holds,
take the indicated $G$. In the first case take any degree-$D$
annihilator. In either case put $s_p=m_p(G)/D$ at each root
and $k_p=\lceil d s_p\rceil-1$. Then $0<s_p-k_p/d\le1/d$ and
\[
 b_p(s_p)\le 2\epsilon+\frac{H_p(n,2d,k_p)}{n}
 \le 2\epsilon+\frac{\log\phi(T)}{mn}
       +\frac{\lfloor1/\rho\rfloor\log(d+1)}n
 \le a_N(T)+4\epsilon .
\]
The last step uses $0\le a_N(T)\le1$. The chosen block and the
threshold for $N$ work for every nonzero $T$. This proves the claim.
\end{proof}

\section{Approximating a family of spectral points}\label{sec:net}

Theorem~\ref{thm:fixed} fixes the spectral point before the size
begins to grow. We need a uniform argument when the maximizing
point can change with the tensor. A one-sided estimate suffices.

\begin{theorem}\label{thm:net}
Let $\Omega$ be compact and let $\phi_x$, $x\in\Omega$, be normalized
spectral points such that $x\mapsto\phi_x(X)$ is continuous for every
fixed finite array $X$. Fix a finite alphabet $I$ and $\epsilon>0$.
There are a finite set $S\subseteq\Omega$ and a threshold $M$
such that for every $y\in\Omega$ there is $x\in S$ satisfying
\begin{equation}\label{eq:net}
 \frac{\log\phi_y(Y)}N\le\frac{\log\phi_x(Y)}N+\epsilon
\end{equation}
for every $N\ge M$ and every nonzero three-leg array $Y$ on
words of length $N$ over $I$, invariant under simultaneous
permutations of the positions.
\end{theorem}

\begin{proof}
Fix $x$. We prove the inequality in a neighborhood of $x$.
Write $B=|I|^3$. The empty alphabet gives no nonzero inputs for
positive $N$, so take $B\ge1$. Put $u=2^{\epsilon/6}$ and choose
$h\ge1$ so that the number of joint frequency tables on a block
of length $h$ satisfies
\[
 w=\binom{h+B-1}{h}\le u^h=:\delta .
\]
This is possible by polynomial growth. Fix an integer $t\ge1$
with $B^h\le\delta^t$.

\paragraph{Symmetric coefficient lists.}
For $N=hm$, each block of three words is determined up to a
simultaneous permutation by its table in a set $\mathcal A$ of
size $w$. Write $p$ for the resulting symmetric list on
$\mathcal A^m$ and associate to it
\[
 F_p(X)=\sum_{a\in\mathcal A^m}p(a)\prod_{j=1}^m X_{a_j}.
\]
The correspondence is injective on symmetric lists since the
coefficient of each monomial is the common entry on its orbit
times the size of the orbit. A Taylor coefficient
$[Z^\beta]F_p(X+Z)$ of order $r=|\beta|$ is the polynomial for
the list obtained by fixing $r$ letters with counts $\beta$,
times $\binom mr$ times the number of ordered $r$-letter words with counts $\beta$. Indeed, one chooses the
positions and then assigns these letters. Fix one representative
of each table. The corresponding operation on the original array
is a restriction in each leg, so it does not increase $\phi_x$.

\paragraph{A finite list for every level.}
For $z=\delta^j$, $0\le j\le t$, consider the nonzero symmetric
lists of every positive degree $m$ whose arrays have
$\phi_x(Y)\le z^m$. Skip empty families. Apply the product
approximation theorem \cite[Theorem~3.1]{uniform} to the homogeneous
polynomials $F_p$ in this family, with integer parameters $t,t+1$.
It selects finitely many nonzero Taylor coefficients, each from
a degree $m_0$ with order $r$ satisfying $(t+1)r\le m_0$.
Every $F_p$ lies in the span of products of the selected polynomials
and a residual monomial of degree at most $m/t+C$.
The constant is independent of $m,p$. The theorem permits powers
of the selected polynomials of a common positive degree, which
we regard as repeated factors.

Write $s=m_0-r>0$ for the degree of a selected polynomial.
The associated restricted array has $\phi_x$ at most
$z^{m_0}\le(z\delta)^s$, because $tr\le s$ and $z\le\delta^t$.
There are only finitely many choices over all levels, so on one
neighborhood of $x$ the corresponding $\phi_y$ are at most
$(z\delta^2)^s$.

\paragraph{Returning to arrays.}
A product of polynomials comes from the tensor product of their
ordered lists. Symmetrizing the lists preserves the polynomial.
By injectivity on symmetric lists, the original $p$ therefore
belongs to the span of permutations of the ordered product lists.
The permutations are invertible on the three grouped legs.
At most $w^m$ terms suffice by dimension. A residual letter has
value at most $B^h$ by the number of entries in the block, so the
residual monomial costs at most
$(B^h)^{m/t+C}\le\delta^m(B^h)^C$.
Using also $w^m\le\delta^m$, we obtain
\[
  \phi_y(Y)\le C_1(z\delta^4)^m
\]
with a common constant over the finite grid. Round $\phi_x(Y)^{1/m}$
up to the next grid value, using $1\le\phi_x(Y)\le B^{hm}$.
This gives $\phi_y(Y)\le C_1\delta^{5m}\phi_x(Y)$.

For $N=hm+r$ with $0\le r<h$, fix the final $r$ positions in all
legs. There are at most $B^r$ slices, each invariant in the
first $hm$ positions and of $\phi_x$ at most $\phi_x(Y)$.
Returning a slice to its coordinates uses local maps. Summing gives
$\phi_y(Y)\le C_2 u^{5N}\phi_x(Y)$ for $N\ge h$, with a constant
independent of $N,Y,y$ in this neighborhood. Absorb $C_2$ into
$u^N$ for large $N$. A finite subcover and the maximum of its
thresholds prove \eqref{eq:net}.
\end{proof}

\section{The rank formula}\label{sec:rankformula}

Write $R$ for ordinary complex tensor rank,
$\underline R$ for border rank in the usual complex topology,
and $\widetilde R(X)=\inf_{j\ge1}R(X^{\boxtimes j})^{1/j}$ for
asymptotic rank. We use Strassen's spectral theorem in its
pointwise topology \cite[Theorem~1.1, Definition~1.5 and
Proposition~1.6]{CVZ}. The spectrum is compact, evaluation on
a fixed array is continuous, and
$\widetilde R(X)=\max_\phi\phi(X)$. The inequality
$\phi(X)\le \widetilde R(X)$ also follows directly by bounding
the spectral value of each power by its rank.

For the analogous span argument with Zariski closure see
\cite[Lemma~2.3]{CHNVZ}. We give the short proof in the usual topology.

\begin{lemma}\label{lem:border}
For a three-leg array $X$ on $I\times I\times I$, with $M=|I|^3$,
\[
 R(X^{\boxtimes j})\le\binom{M+j-1}{j}\underline R(X)^j
 \quad(j\ge1),\qquad
 \widetilde R(X)\le\underline R(X)\le R(X).
\]
\end{lemma}
\begin{proof}
Put $r=\underline R(X)$. Before regrouping legs the power belongs
to the symmetric power of the tensor space. The map into this
space is polynomial, so the image of $X$ lies in the closure of
the images of arrays of rank at most $r$. Their span is closed by
finite dimensionality. A basis of the span selected from these
images has at most $\binom{M+j-1}j$ members. Each has rank at most
$r^j$ after regrouping, proving the first bound. Take $j$th roots
and use polynomial growth in $j$ for fixed $M$. The remaining
inequality follows by inclusion in the closure.
\end{proof}

\begin{theorem}\label{thm:variation}
Uniformly for nonzero invariant forms $T$ and all numbers $r$
with $\widetilde R(T)\le r\le R(T)$,
\begin{equation}\label{eq:variation}
 \boxed{\displaystyle\frac{\log r}{N}=\sup_\phi E_{\phi,D}(\ell)+o(1).}
\end{equation}
The supremum of the normalized logarithms over the nonzero
coefficient lists tends to $g=\sup_\phi g_\phi$, for every choice
of $r$ in this range on each input.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:net} to the binary extension from
Section~\ref{sec:blocks}. The chosen point $\phi_x$ works
simultaneously for all the Taylor coefficients and for $T$.
Taking maxima through any order and passing to the limit along
an even sequence at density $\alpha$ gives
\[
 b_{\phi_y}(\alpha,p,s)\le b_{\phi_x}(\alpha,p,s)+\epsilon
 \qquad\text{for every $p,s$.}
\]
Taking the maximum over roots and the infimum over the same
annihilators gives $E_{\phi_y,D}(\ell)\le E_{\phi_x,D}(\ell)+\epsilon$.
Hence the maxima over this finite list approximate from below
both $\sup_\phi E_{\phi,D}(\ell)$ and $N^{-1}\log\widetilde R(T)$
within $\epsilon$. The difference between the two finite maxima tends to zero by
Theorem~\ref{thm:fixed} on the finite list.

The binary extension preserves every spectral value, hence also
asymptotic rank, as well as ordinary rank. The fixed-field
comparison \cite[Theorem~6.3]{uniform} over $\mathbb C$ for
simultaneously invariant arrays on a fixed alphabet gives $R(T)\le2^{\epsilon N}\widetilde R(T)$
for all sufficiently large $N$. This proves \eqref{eq:variation}
by arbitrariness of $\epsilon$. Lemma~\ref{lem:border} includes
border rank in the assertion.

Finally $E_{\phi,D}(\ell)\le g_\phi$ bounds the supremum in the
last assertion from above in the limit. For the lower bound use
any fixed $\phi$ and take the largest $\phi(F_j)$ over $0\le j\le D$.
Its normalized logarithm tends to $g_\phi$. Now take the supremum
over $\phi$.
\end{proof}

For each prescribed error, the estimates in
Theorems~\ref{thm:fixed} and~\ref{thm:variation} hold throughout
some range $N\ge N_0$, $3t\le N$, $|t/N-\alpha|<\delta$ with
$\delta>0$. Otherwise taking counterexamples with $N\ge j$ and
$|t/N-\alpha|<1/j$ would contradict the corresponding sequential
estimate.

\section{One test for all inputs below a threshold}\label{sec:threshold}

For a fixed $\phi$, choose $y<g_\phi$ and put
\[
 \mathcal S_\phi(y)=\{p:b_p(0)\le y\},\qquad
 \sigma_p(y)=\max\{s\in[0,1]:b_p(s)\le y\}
 \quad (p\in\mathcal S_\phi(y)).
\]
The set of centres is finite and each maximum exists and is less
than one by Theorem~\ref{thm:profile}.

\begin{theorem}\label{thm:threshold}
We have
\begin{equation}\label{eq:shares}
 \sum_{p\in\mathcal S_\phi(y)}\sigma_p(y)<1 .
\end{equation}
Write $L_p=v-zu$ for $p=[1:z]$ and $L_\infty=u$. Define
\[
 C_{\phi,y,D}=\prod_{p\in\mathcal S_\phi(y)}
 L_p^{\lfloor D\sigma_p(y)\rfloor},\qquad a=\deg C_{\phi,y,D}.
\]
For every $D\ge1$ and nonzero $\ell$ the infimum in
\eqref{eq:cost} is attained, and
\begin{equation}\label{eq:threshold}
 \boxed{\displaystyle E_{\phi,D}(\ell)\le y
  \quad\Longleftrightarrow\quad
  \ell(C_{\phi,y,D} S_{D-a})=0 .}
\end{equation}
\end{theorem}
\begin{proof}
Suppose the sum in \eqref{eq:shares} is at least one.
Take $\lfloor D\sigma_p(y)\rfloor+1$ coefficients at each centre.
The total is strictly greater than $D$, since the set is then
nonempty. All selected orders have normalized logarithm at most
$y+o(1)$ uniformly by \eqref{eq:uniform}. Yet these coefficients span
the whole space by Theorem~\ref{thm:jets}. There are at most
$|\mathcal S_\phi(y)|(D+1)$ of them, so the full initial segment
at any point has normalized logarithm at most $y+o(1)$. This
contradicts the limit $g_\phi$.

At any fixed $D$ the candidates of cost at most any $z<g_\phi$
form a finite set up to scaling. Their roots lie in
$\mathcal S_\phi(z)$ and their multiplicities are bounded by $D$.
If there is one candidate of cost below $g_\phi$, apply finiteness
with its cost as $z$. Otherwise all candidates have cost exactly
$g_\phi$. This proves attainment in both cases.

An annihilator of cost at most $y$ divides $C_{\phi,y,D}$,
by the definition of each $\sigma_p$. Its multiples of degree
at most $D$ still annihilate. Conversely, if $C_{\phi,y,D}$
annihilates, it has positive degree because $\ell\ne0$, and
monotonicity gives cost at most $y$. This proves \eqref{eq:threshold}.
\end{proof}

\begin{proposition}\label{prop:length}
If $0\le y<g_\phi$, then
\begin{equation}\label{eq:length}
 \sum_{p\in\mathcal S_\phi(y)}\sigma_p(y)\le y/g_\phi .
\end{equation}
For any finite set $A$ of centres, $\sum_{p\in A}\tau_p\le1$.
For every $y<g_\phi$ one also has
\[
 \sum_{p:\,b_p(0)<y}\sigma_p(y)
      \frac{g_\phi-b_p(0)}{y-b_p(0)}\le1 .
\]
Centres with $b_p(0)=y<g_\phi$ have zero share.
\end{proposition}
\begin{proof}
The first bound uses only the block formula and \eqref{eq:shares}.
For $0<s\le t'\le1$, multiplying the rate $x$ at $t'$ by $s/t'$
preserves admissibility at $s$ in \eqref{eq:capacity}, with the
same fee. Thus $b_p(s)\ge(s/t')b_p(t')$.
If the sum $B$ in \eqref{eq:length} exceeded $y/g_\phi$,
then $0<B<1$ and $y\le z=y/B<g_\phi$.
For each eligible $p$ take $s=\sigma_p(y)$ and $t'=s/B\le1$.
We have $b_p(t')\le z$ by scaling for $s>0$ and directly for $s=0$.
The shares at $z$ would sum to at least one, a contradiction.

Likewise, if $T_0=\sum_{p\in A}\tau_p>1$, take $s_p=\tau_p/T_0$
at the centres of positive $\tau_p$. The largest $b_p(s_p)$
among them is below $g_\phi$, yet the corresponding shares sum
to at least one. Finally, for $b_p(0)\le y<g_\phi$ we have
$\tau_p>0$. Concavity gives
\[
 b_p(s)\ge b_p(0)+(g_\phi-b_p(0))s/\tau_p
 \qquad(0\le s\le\tau_p).
\]
Set $s=\sigma_p(y)$. Each summand of the weighted bound is
at most $\tau_p$, and equality $b_p(0)=y$ forces $s=0$.
\end{proof}

\begin{corollary}\label{cor:common}
Fix $\alpha,\phi$ and $\delta>0$. There are a finite set of
centres, lengths $l_p(D)$ and a number $\eta>0$ with
$\sum_p l_p(D)\le(1-\eta)D$ such that eventually every nonzero
$T$ with $a_N(T)\le g_\phi-\delta$ lies in the common span
\[
 \operatorname{span}
 \{X_{p,i}^{N,t}:0\le i<l_p(D)\}.
\]
The centres and fractions $\sigma_p$ in the rule
$l_p(D)=\lfloor D\sigma_p\rfloor$ can be chosen before the
sequence of sizes. The span itself depends on $N,t$. The same
conclusion holds with $N^{-1}\log\widetilde R(T)$ and $g$ in
place of $a_N(T)$ and $g_\phi$, hence also for border and
ordinary rank. In either assertion, writing $g_*$ for the relevant
top value, for any $0<\epsilon<\delta\le g_*$ one may take
$\eta=(\delta-\epsilon)/g_*$.
\end{corollary}
\begin{proof}
A drop larger than the top value gives no inputs. Otherwise fix
$0<\epsilon<\delta$. For the fixed point take $y=g_\phi-\delta+\epsilon$.
Theorem~\ref{thm:fixed} bounds every indicated cost by $y$ eventually.
Use \eqref{eq:threshold} and \eqref{eq:jet} with
$l_p(D)=\lfloor D\sigma_p(y)\rfloor$. Equation~\eqref{eq:length}
gives the stated saving.

For rank take one $\phi$ with $g_\phi>g-\epsilon/2$. Every input
in question satisfies $a_N(T)\le g-\delta$, since
$\phi(T)\le\widetilde R(T)$. Its drop at this point is at least
$g_\phi-(g-\delta)>\delta-\epsilon/2$.
With fixed-point error at most $\epsilon/2$ we can use
$y=g-\delta+\epsilon/2<g_\phi$. Now
$1-y/g_\phi\ge(\delta-\epsilon)/g$ as required.
\end{proof}

\section{Sparse coefficients and individual exponents}\label{sec:sparse}

For sparse lists, the Taylor spans at $0$ and $\infty$ suffice below
any fixed threshold short of the top. The support bound
\eqref{eq:support} also follows from linear independence of finite
polynomial-exponential sequences over $\mathbb C$
\cite[Lemma~5]{Sah}. For algebraic data, Bell et al.\
\cite[Lemma~2.9]{BGNS} prove uniqueness if the two representation
ranks sum to at most the sequence length. They count
$1+\deg P_z$ per nonzero term $P_z(j)z^j$ with distinct $z\ne0$. Their Remark~2.13 on polynomial
multiplication assumes input rank at most half that length.
For codes on consecutive powers of a root of unity see Kaltofen and
Pernet \cite[Theorem~3]{KP}. We prove \eqref{eq:support} by window tests.

\begin{theorem}\label{thm:support}
Choose finitely supported nonnegative integer lengths $l_p$ of
total $k\le D+1$. Let $U(l)$ be the span of the indicated initial
Taylor functionals on $S_D$. Put
\[
 e=l_0,\quad f=l_\infty,\quad
 r=\#\{p\notin\{0,\infty\}:l_p>0\},\qquad
 I=\{i:0\le i\le D,\ e\le i,\ i+f\le D\}.
\]
If $c\in U(l)$ and $w=\#\{i\in I:c_i\ne0\}$, then
\begin{equation}\label{eq:support}
  w=0\qquad\text{or}\qquad rw>D+1-k .
\end{equation}
In particular, if $k+r|S|\le D+1$ for $S=\{i:c_i\ne0\}$,
then $c\in U(l)$ exactly when $S$ is contained in the two
endpoint intervals $i<e$ or $i+f>D$.
\end{theorem}
\begin{proof}
Write $G=\prod_p L_p^{l_p}$, $g(x)=G(1,x)$, and let $A(x)$
be the product of the distinct monic linear factors of $g$
away from zero. Thus $\deg A=r$, $\deg g=k-f$, and
$g$ starts in degree $e$. By Theorem~\ref{thm:jets} membership
in $U(l)$ is equivalent to the windows of $G$ with shifts
$j\ge0$, $j+k\le D$. For $k=D+1$ this is the empty test.
When $r=0$ the span uses only endpoint vectors, so $w=0$.

Assume $r,w>0$ and $k+rw\le D+1$. In particular $k\le D$.
For any index $a$, multiplication of the entries $c_i$ by $i-a$
allows us to replace $g$ by $gA$ at the cost of $r$ degrees.
Indeed, the test at shift $j$ on the new list is the original
functional applied to
\[
  x^j\big(x(gA)' +(j-a)gA\big).
\]
Here $g$ divides $xAg'$ by multiplicity at each finite root.
The quotient of the displayed polynomial by $g$ has degree at most
$j+r\le D-k$ for any new shift. The same argument repeats with
the same $A$, because the set of nonzero roots does not change.

The elimination step is illustrated in Figure~\ref{fig:sparse}.
Fix an occupied $i\in I$ and eliminate the other $w-1$ occupied
indices in $I$ one by one. The remaining value at $i$ is nonzero.
The final polynomial $H=gA^{w-1}$ has formal degree
$k'=k+(w-1)r$, degree $k'-f$ and order $e$ at zero.
No test sees either endpoint interval, so
\[
 [x^j]H=0\qquad(0\le j\le i,\quad i<j+D+1-k').
\]
The gap has length $D+1-k'\ge\deg A=r$, counting negative
indices as zero. Since $e\le i$, $A(0)\ne0$ and $H\mid AxH'$,
the argument of Section~\ref{sec:rising} rules out later terms. Thus
$\deg H+D+1-k'\le i$, contradicting $i+f\le D$.
For $w=0$ the endpoint vectors suffice.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.72cm,y=.72cm,every node/.style={font=\small}]
\foreach \y in {0,-1.6} {
 \fill[black!12] (0,\y) rectangle (3,\y+.7);
 \fill[black!12] (13,\y) rectangle (15,\y+.7);
 \draw[ink] (0,\y) rectangle (15,\y+.7);
 \foreach \j in {1,...,14} \draw[ink!65] (\j,\y)--(\j,\y+.7);
 \foreach \j in {0,2,8,11,14} \fill[ink] (\j+.5,\y+.35) circle (2pt);
}
\fill[ink] (4.5,.35) circle (2pt);
\draw (4.5,-1.25) circle (2pt);
\node at (1.5,1.15) {$e$};
\node at (8,1.15) {interior $I$};
\node at (14,1.15) {$f$};
\draw[->] (4.5,-.08)--(4.5,-.82);
\node[right] at (4.65,-.45) {remove index $a$};
\node[right] at (15.25,.35) {$k$};
\node[right] at (15.25,-1.25) {$k+r$};
\node[left] at (-.2,.35) {$c_i$};
\node[left] at (-.2,-1.25) {$(i-a)c_i$};
\end{tikzpicture}
\caption{One elimination in the proof of Theorem~\ref{thm:support}
(schematic). Filled dots mark nonzero coefficients. The open circle
marks the eliminated entry. The two shaded endpoint intervals
stay fixed while the formal degree at right increases by $r$.}
\label{fig:sparse}
\end{figure}

\begin{example}[Sharpness]\label{ex:sharp}
Fix integers $r,m\ge1$, $n\ge rm+1$, $e,f\ge0$. Put
$D=n+e+f-1$ and $G=v^eu^f(v^r-u^r)^m$ of degree $k=e+f+rm$.
Its nonzero finite roots are the $r$ distinct $r$th roots of unity.
Pad a list of length $n$ with $e$ initial and $f$ final zeros.
In the unpadded list, indexed from zero, put
$\binom{a}{m-1}$ at $ra+r-1$ for $a\ge0$ and zero elsewhere.
The windows of $G$ take $m$ forward differences of step $r$
in this list. They vanish by Pascal's identity on the indicated
residue class and trivially on the others. In the indicated class
precisely the entries with $a<m-1$ vanish, so
\[
 w=\lfloor n/r\rfloor-m+1=\lfloor(D+1-k)/r\rfloor+1 .
\]
Thus the integer lower bound is attained, with $rw=D+2-k$
exactly when $n\equiv r-1\pmod r$. This concerns the finite
support bound alone.
\end{example}

\paragraph{Endpoint costs.}
Fix $\phi$ and $D\ge1$. Abbreviate $b_\phi(\alpha,p,s)$ by
$b_p(s)$. To include coordinate $i$ at zero takes $i+1$
coefficients. With the analogous convention at infinity put
\[
 u_j=\min\{(j+1)/D,1\},\qquad
 M_i=\min\{b_0(u_i),b_\infty(u_{D-i})\},\qquad M=\max_{i\in S}M_i.
\]
We use $c$ also for the functional $\ell$ in \eqref{eq:cost}.

\begin{proposition}\label{prop:sparsecost}
For $c\ne0$, $E_{\phi,D}(c)\le M$. For each $\epsilon>0$ there is
a $\kappa>0$, depending only on $\alpha,\phi,\epsilon$, such that
\[
  |S|\le\kappa D,\quad E_{\phi,D}(c)\le g_\phi-\epsilon
      \quad\Longrightarrow\quad E_{\phi,D}(c)=M .
\]
\end{proposition}
\begin{proof}
At a threshold $z<g_\phi$ write $l_p(z)=\lfloor D\sigma_p(z)\rfloor$
on the eligible set, zero elsewhere. We have
\[
 i<l_0(z)\ \Longleftrightarrow\ b_0(u_i)\le z,\qquad
 D-i<l_\infty(z)\ \Longleftrightarrow\ b_\infty(u_{D-i})\le z.
\]
For $i<D$ the first test at an eligible centre is
$i+1\le D\sigma_0(z)$. For $i=D$ both sides are false, and
the same holds for ineligible centres. The second test reverses
the order. If $M<g_\phi$, use $z=M$ in \eqref{eq:threshold}.
The endpoints contain all occupied coordinates, giving the
upper bound. At $M=g_\phi$ it is automatic.

Take $y=g_\phi-\epsilon$. By \eqref{eq:shares},
$\eta=1-\sum_p\sigma_p(y)>0$, extending shares by zero.
Let $r_y$ count the eligible centres at $y$ other than $0,\infty$.
Choose $\kappa=\eta/\max\{1,r_y\}$.
For $z=E_{\phi,D}(c)\le y$ the eligible sets and shares at $z$
are bounded by those at $y$. Thus $k=\sum_p l_p(z)\le(1-\eta)D$
and $r\le r_y$. For $|S|\le\kappa D$ this gives
$k+r|S|\le D$. By \eqref{eq:threshold} we have membership at
$z$ itself. Theorem~\ref{thm:support} forces all occupied indices
into its endpoint intervals, proving $M\le z$.
\end{proof}

\begin{theorem}\label{thm:sparse}
Put
\[
 L_\phi(s)=\min\{b_\phi(\alpha,0,s),b_\phi(\alpha,\infty,1-s)\},
 \qquad L(s)=\sup_\phi L_\phi(s).
\]
These functions are continuous on $[0,1]$.
For ordinary, border or asymptotic rank $r$, if $S$ is nonempty
and $|S|=o(D)$, then
\begin{equation}\label{eq:sparse}
 \frac{\log r(T)}N
 =\max_{i\in S}L(i/D)+o(1)
 =\frac1N\log\max_{i\in S}r(F_i)+o(1).
\end{equation}
For every $\delta>0$ there is $\kappa_\delta>0$ such that both
approximations to $\log r(T)/N$ have error less than $\delta$
eventually for all $1\le|S|\le\kappa_\delta D$.
In particular $\log r(F_i)/N\to L(s)$ whenever $i/D\to s$.
All statements hold at any fixed spectral point with
$r=\phi$, $L=L_\phi$ and its own constants.
\end{theorem}
\begin{proof}
For fixed $\phi$ the two shifts from $i/D$ and $1-i/D$ to
$u_i$ and $u_{D-i}$ are at most $1/D$. Thus
$\max_i|M_i-L_\phi(i/D)|\to0$ by uniform continuity.
Proposition~\ref{prop:sparsecost} gives $0\le M-E_{\phi,D}(c)<\epsilon$
for $|S|\le\kappa D$, since $M\le g_\phi$. Apply
Theorem~\ref{thm:fixed} to obtain the first approximation at $\phi$.

For rank choose the finite list $A$ of Theorem~\ref{thm:net}
with tolerance $\epsilon$. As in Theorem~\ref{thm:variation},
for each $\psi$ one and the same $\phi\in A$ gives
\[
 L_\psi(s)\le L_\phi(s)+\epsilon,\qquad
 E_{\psi,D}(c)\le E_{\phi,D}(c)+\epsilon
\]
for every $s\in[0,1]$, $D\ge1$ and $c\ne0$. In particular $L$ is uniformly approximated
by finite maxima of continuous functions. Take the minimum of
the positive support fractions over $A$. At each point in $A$
the cost and the maximum of $L_\phi(i/D)$ over $S$ then differ
by at most $\epsilon+o(1)$ uniformly. Comparing each supremum
with this finite maximum, and commuting the two finite maxima,
bounds the difference between $\mathcal E_D(c)$ and
$\max_{i\in S}L(i/D)$ by $2\epsilon+o(1)$.
Use \eqref{eq:variation}.

In both arguments choose $\epsilon$ small enough to put the
first error below $\delta/2$. The same estimate on every
singleton gives the second error below $\delta$. The fractions
were chosen before the sequence of sizes. This proves uniformity
under any bound $w_D=o(D)$, and continuity gives the individual limits.
\end{proof}

\begin{corollary}\label{cor:plateau}
The function $L_\phi$ is concave and attains $g_\phi$ precisely on
$[\tau_0,1-\tau_\infty]$. It is strictly increasing on $[0,\tau_0]$
and strictly decreasing on $[1-\tau_\infty,1]$.
Moreover $\max_s L(s)=g$.
\end{corollary}
\begin{proof}
The minimum of two concave functions is concave, as their
hypographs intersect. Proposition~\ref{prop:length} gives
$\tau_0+\tau_\infty\le1$. Both entries of the minimum equal
$g_\phi$ exactly on the indicated interval. To its left
$L_\phi=b_0$, and to its right $L_\phi(s)=b_\infty(1-s)$.
Use Theorem~\ref{thm:concave}. The continuous $L$ has a maximum
bounded by $g$ and at least $g_\phi$ for every $\phi$.
\end{proof}

The supremum argument gives no concavity assertion for $L$.

\section{Algebraic centres}\label{sec:algebraic}

Call a projective point algebraic if it belongs to
$\mathbb P^1(\overline{\mathbb Q})$. Let $E^{\rm alg}_{\phi,D}$
denote \eqref{eq:cost} restricted to annihilators with algebraic
roots, assigning $g_\phi$ if the restricted family is empty.
When the family is nonempty, the same finiteness argument as in
Theorem~\ref{thm:threshold} gives a minimum.

\begin{theorem}\label{thm:algebraic}
The rank assertion of Corollary~\ref{cor:common} admits algebraic
centres. Replacing $E_{\phi,D}$ by $E^{\rm alg}_{\phi,D}$
in \eqref{eq:variation} changes the supremum over $\phi$
by $o(1)$ uniformly over the nonzero inputs.
\end{theorem}
\begin{proof}
First, ordinary rank is unchanged by any automorphism $\gamma$
of $\mathbb C$ fixing $\overline{\mathbb Q}$. The harmonic equations
and the $F_j$ have rational coefficients. Evaluate the original
form on the inverse images of the chosen basis under $\gamma$.
This sampling cannot increase rank. Applying $\gamma$ to each
summand of a rank decomposition gives a decomposition of the
conjugated form in the chosen basis.
Apply the inverse automorphism for equality. We use no such law
for an individual spectral point.

\paragraph{Removing transcendental roots.}
Fix $\phi,y$ as in Theorem~\ref{thm:threshold}. For large $D$
suppose every conjugate coefficient list has cost at most $y$ at
this point. Then every conjugate of $C=C_{\phi,y,D}$ annihilates
$\ell$, by \eqref{eq:windows} and \eqref{eq:threshold} applied to
the inversely conjugated list. By \eqref{eq:shares} these forms
have at most a fixed number of distinct roots and degree at most
$(1-\eta)D$ for a fixed $\eta>0$. If necessary decrease $\eta$ to
make it less than one. Theorem~\ref{thm:min} gives a finite list
of minimal divisors for this $\ell$ covering every conjugate.
Let $A$ be the union of the roots in the list.

An automorphism fixing $\overline{\mathbb Q}$ can move all the
transcendental roots of $C$ outside $A$ at once. A single
transcendental number belongs to a transcendence basis and can
be moved outside any finite set by permuting that infinite basis
and extending to the algebraic closure. For the induction step,
keep one root $p$ aside. For each transcendental $q\in A$ choose
$\tau_q$ sending $q$ outside $A$. First move the other roots
outside $A\cup\bigcup_q\tau_q^{-1}(A)$ by induction. If $p$
has landed in $A$, say at $q$, compose with $\tau_q$.

Some minimal annihilator in the list divides the resulting
conjugate. All its roots are algebraic, so it divides the product
$C^{\rm alg}$ obtained from $C$ by retaining just the algebraic
factors with their multiplicities. Thus this single product
annihilates $\ell$. The size threshold depends on $\phi,y$ and
$\alpha$, independently of $\ell$.

For the quantitative rank assertion choose $\phi,y$ as in
Corollary~\ref{cor:common}. For large sizes the normalized
logarithm of ordinary rank is at most $g-\delta+\epsilon/4$
for every input in the assertion, by the uniform comparison with
asymptotic rank. The same bound holds on all its conjugates.
It therefore bounds $a_N$ on these conjugates. Apply
Theorem~\ref{thm:fixed} with error $\epsilon/4$ to bound
all their costs by $y$. Retaining the algebraic factors only
decreases the total length, so the saving is unchanged.

\paragraph{The restricted cost.}
Let $x=N^{-1}\log R(T)$. Fix $\epsilon>0$ and take the finite list
in Theorem~\ref{thm:net}. Its profile comparison applies also
to the restricted infimum, including the empty case by evaluating
the full profile. At any point $\phi$ of the list, all conjugate
inputs have cost at most $x+\epsilon$ for large $N$ by
\eqref{eq:variation}. If $g_\phi\le x+2\epsilon$, we already
have $E^{\rm alg}_{\phi,D}\le x+2\epsilon$. Otherwise choose a
grid point
\[
 y=(\lfloor x/\epsilon\rfloor+2)\epsilon,\qquad
 x+\epsilon\le y\le x+2\epsilon<g_\phi.
\]
Only finitely many such thresholds below $g_\phi\le1$ are
needed. Applying the preceding argument at this threshold gives
$E^{\rm alg}_{\phi,D}\le x+2\epsilon$. Consequently
\[
 \sup_\phi E_{\phi,D}(\ell)
 \le \sup_\phi E^{\rm alg}_{\phi,D}(\ell)
 \le x+3\epsilon .
\]
Use \eqref{eq:variation} and let $\epsilon$ tend to zero.
\end{proof}

\begin{corollary}\label{cor:moving}
Suppose that $p_N$ eventually leaves every fixed finite set.
Then for $T=V_{N,t}(p_N)$ and each fixed $\phi$,
\[
  N^{-1}\log\phi(T)\to g_\phi,\qquad N^{-1}\log R(T)\to g .
\]
The rank conclusion holds also when
$p_N$ is eventually transcendental, including at a fixed
transcendental point.
\end{corollary}
\begin{proof}
An evaluation at $p_N$ cannot annihilate all degree-$D$ multiples of
a form nonzero there. Multiply by a power of a coordinate nonzero at
$p_N$. For a moving point, \eqref{eq:threshold} therefore forces each
fixed-point cost to tend to its full value, since each strict
threshold uses only finitely many centres. Take the supremum for
the rank lower bound and use the full profiles for the upper bound.
At a transcendental point no annihilator with only algebraic roots
exists. The restricted cost equals the full value for every point
of the spectrum, so Theorem~\ref{thm:algebraic} gives the result.
\end{proof}

\section{A rational flag and a finite set of spectral points}\label{sec:flag}

For fixed $\alpha,D$ write $V=S_D^*=\mathbb C^{D+1}$ in dual
monomial coordinates. We give two finite descriptions of the
same variational value $\mathcal E_D(c)=\sup_\phi E_{\phi,D}(c)$
from \eqref{eq:variation}. Here we take the full complex spectrum.

\begin{theorem}\label{thm:flag}
For $D\ge1$ there are a set $A_D$ of at most $D+1$ spectral
points, a basis $v_1,\ldots,v_{D+1}$ of $V$ with rational
coordinates and real weights $\lambda_1\le\cdots\le\lambda_{D+1}=g$
such that, simultaneously for every nonzero $c=\sum_j a_jv_j$,
\begin{equation}\label{eq:flag}
 \mathcal E_D(c)=\max_{\phi\in A_D}E_{\phi,D}(c)
                =\max_{j:a_j\ne0}\lambda_j.
\end{equation}
For each real $y$ the space $U(y)=\{0\}\cup
\{c\ne0:\mathcal E_D(c)\le y\}$ is cut out by rational linear
equations. Equivalently one may apply the window tests of
Theorem~\ref{thm:threshold} at all $\phi\in A_D$ with $y<g_\phi$.
\end{theorem}

For bases adapted to flags, see \cite[Examples 1.5 and 1.11]{BE}.
Here we prove linearity of the cost sublevels, descend to $\mathbb Q$
and find common spectral points. The bound in
\cite[Theorem~1.1]{uniform} controls the prefix needed to represent
an invariant tensor in a rank-one basis of the ambient word space.
Our basis of the coefficient space recovers the variational value
exactly in \eqref{eq:flag}.

Christandl et al.\ \cite[Theorem~1.2]{CHNVZ}
prove Zariski closedness of the sublevel sets of asymptotic rank
in each fixed tensor format. The linear spaces here describe a
variational approximation to rank exponents. For each $\epsilon>0$,
Theorem~\ref{thm:variation} gives, eventually for all $y$,
\[
 \{0\}\cup\{c\ne0:N^{-1}\log r(T)\le y-\epsilon\}
 \ \subseteq\ U(y)\ \subseteq\
 \{0\}\cup\{c\ne0:N^{-1}\log r(T)\le y+\epsilon\}
\]
for each of the three ranks. This leaves a tolerance on each side.

\begin{proof}[Proof of Theorem~\ref{thm:flag}]
For fixed $\phi$ let $U_\phi(y)$ denote the analogous sublevel
with zero adjoined. It is $V$ for $y\ge g_\phi$ and the kernel
of a window test for $y<g_\phi$, by \eqref{eq:threshold}.
In the latter case it is proper, since a nonzero polynomial
has a nonzero coefficient. Thus
$U(y)=\bigcap_\phi U_\phi(y)$ is a subspace. Distinct costs
attained by nonzero inputs give strictly nested nonzero subspaces
in order of increasing cost. There are at most $D+1$ such costs.
Their largest is $g$, since $U(g)=V$ and for any $y<g$ we
can choose $\phi$ with $y<g_\phi$.

\paragraph{Attainment at a spectral point.}
The local comparison proved before taking the finite subcover
in Theorem~\ref{thm:net} applies to the binary extensions.
As in Section~\ref{sec:rankformula}, for every $\phi$ and
$\epsilon>0$ there is a neighbourhood of $\phi$ on which
\[
 b_\psi(\alpha,p,s)\le b_\phi(\alpha,p,s)+\epsilon,\qquad
 E_{\psi,D}(c)\le E_{\phi,D}(c)+\epsilon
\]
for all centres, orders and nonzero inputs. In particular, each
cost is upper semicontinuous in the spectral point and attains
its supremum by compactness. Each profile at fixed $p,s$ is
even continuous in the spectral point. In \eqref{eq:blockformula}
it is a supremum of continuous functions with fixed admissible
set, so it is lower semicontinuous as well.

\paragraph{Choosing common points.}
Start with $W=V$. If $W\ne0$, let $\beta$ be the largest
cost on $W\setminus\{0\}$. Choose an input of this cost and
a point $\phi$ attaining it. Record $\phi$ and replace $W$ by
\[
 W'=W\cap\bigcup_{y<\beta}U_\phi(y).
\]
The union is a subspace because the spaces are nested. The
chosen input lies outside $W'$, and every $c\in W\setminus W'$
satisfies $\beta\le E_{\phi,D}(c)\le\mathcal E_D(c)\le\beta$.
Dimension drops at each step. Hence at most $D+1$ recorded
points suffice, proving the first equality and the window test.

\paragraph{Rationality.}
A field automorphism $\gamma$ of $\mathbb C$ permutes the full
spectrum by $\phi^\gamma(X)=\phi(\gamma^{-1}X)$, acting entrywise.
Conjugation preserves sums, products, diagonals and restrictions
and takes changes of basis to invertible changes of basis.
For the role of field automorphisms in tensor invariants see
Blatter, Draisma and Rupniewski \cite[Section~1.1]{BDR}.
We do not assume that an individual spectral point is invariant.

Let $T(c)$ denote the form with coefficients $c$ and $B$ the
chosen harmonic basis. Since the defining equations and intersection
sums are rational, applying $\gamma^{-1}$ entrywise to $T(\gamma c)$
on $B$ gives $T(c)$ on $\gamma^{-1}B$ in each leg. This is a
restriction of $T(c)$ on $B$, so $\phi^\gamma(T(\gamma c))\le\phi(T(c))$.
Repeat with $\gamma^{-1},\phi^\gamma,\gamma c$ for equality.
Taylor coefficients use integer binomial
coefficients and $\infty$ is fixed. Thus \eqref{eq:blockformula} gives
$b_{\phi^\gamma}(\alpha,\gamma p,s)=b_\phi(\alpha,p,s)$.
Conjugation transports all annihilators bijectively with their
multiplicities, so $E_{\phi^\gamma,D}(\gamma c)=E_{\phi,D}(c)$.
The full cost is invariant and each $U(y)$ is stable under all
field automorphisms. This uses no continuity of $\gamma$.

Any such stable subspace has rational generators. The elements
fixed by every field automorphism are precisely the rationals.
Indeed, the fixed field of
$\operatorname{Gal}(\overline{\mathbb Q}/\mathbb Q)$ is $\mathbb Q$.
Each such automorphism extends to $\mathbb C$ by fixing a
transcendence basis and extending to the algebraic closure.
A transcendental element can be moved as in
Section~\ref{sec:algebraic}. Now normalize a nonzero vector $w$
in the subspace to have one entry equal to one. If some entry
$w_j$ moves under $\gamma$, the vector $d=w-\gamma w$ vanishes
at the normalized entry and $d_j\ne0$. The vector
$w-(w_j/d_j)d$ vanishes at $j$. Both have strictly smaller
support, so induction proves the assertion.

\paragraph{Choosing the basis.}
Repeatedly choose a rational vector of least cost outside the
span already selected. Such a choice is possible by finite
attainment of the costs and rational generation of their
sublevels. Give each new vector its cost as weight. These
weights are nondecreasing. At every $y$ the vectors selected
with weight at most $y$ span $U(y)$, since otherwise a further
rational choice would have been possible at that level.
This proves the second equality in \eqref{eq:flag}.
Each standard basis vector has rational coordinates in the new
basis. Indeed, applying a field automorphism preserves both the
vector and the basis, so uniqueness fixes the coordinates.
Setting the coordinates of weight greater than $y$ to zero
therefore gives rational linear equations.
\end{proof}

\begin{corollary}\label{cor:independent}
Let $c\ne0$ have support $S$. If the family $(c_i)_{i\in S}$
is linearly independent over $\mathbb Q$, then
\[
 \mathcal E_D(c)=\max_{i\in S}\mathcal E_D(e_i),
\]
where $e_i$ selects coefficient $i$. For full support the value
is $g$. For all three ranks, uniformly under this independence
hypothesis, $\log r(T)/N$ differs from
$\max_{i\in S}\log r(F_i)/N$ by $o(1)$, with no bound on $|S|$.
\end{corollary}
\begin{proof}
A subspace generated over $\mathbb C$ by rational vectors is
preserved by applying any $\mathbb Q$-linear functional
$f:\mathbb C\to\mathbb Q$ coordinatewise. On a combination
of rational vectors this merely applies $f$ to the multipliers.
For each occupied $i$ choose such a functional taking $c_i$
to one and the other occupied entries to zero, by extending
from their rational span. Thus $c\in U(y)$ forces $e_i\in U(y)$
for all $i\in S$. The converse follows by linearity.
For full support all axes are needed, so the value is the largest
weight. Use \eqref{eq:variation} on $c$ and on the axes for the
rank assertion.
\end{proof}

For ordinary rank there is also a direct finite comparison under
the same independence assumption.
The span of the conjugates of $c$ under all field automorphisms
is stable, hence rationally generated by the argument above.
It contains every occupied axis and is supported on $S$.
Select a basis of $|S|$ conjugates. Their forms have the same
ordinary rank as $T$ by the basis argument in
Section~\ref{sec:algebraic}, valid for all field automorphisms.
Expressing each occupied term in this basis and using the original
expansion for the other direction gives
\begin{equation}\label{eq:finite-rank}
 \max_{i\in S}R(F_i)\le |S|R(T),\qquad
 R(T)\le |S|\max_{i\in S}R(F_i).
\end{equation}

\section{Explicit coefficients with maximal initial exponent}\label{sec:application}

For $0\le J\le D$ put
\[
 s_J=\frac{\min(J+1,D)}D,\qquad
 \Gamma(\alpha,s)=\sup_\phi b_\phi(\alpha,p_0,s),
\]
where $D\ge1$. Write $e_i$ for the functional selecting coefficient
$i$. A first consequence of the common test is an exact finite
identity for the variational costs.

\begin{proposition}\label{prop:prefix}
For each fixed $\phi$,
\[
 \max_{0\le i\le J} E_{\phi,D}(e_i)=b_\phi(\alpha,p_0,s_J).
\]
Taking the supremum over $\phi$ inside the maximum on the left
gives $\Gamma(\alpha,s_J)$ on the right.
\end{proposition}
\begin{proof}
For $J<D$ the form $v^{J+1}$ annihilates every list supported
in $0,\ldots,J$. When $J=D$ use the common endpoint bound.
Conversely let $y$ be the maximum on the left. If $y<g_\phi$,
Theorem~\ref{thm:threshold} supplies the same annihilator
$C_{\phi,y,D}$ for every $e_i$, $0\le i\le J$. Its first
$J+1$ coefficients vanish, taking coefficients past the degree
to be zero. Indeed use the pure $u$-power for the remaining degree.
Thus its order at the origin exceeds $J$, and
$b_\phi(\alpha,p_0,s_J)\le y$. The case $y=g_\phi$ is immediate.
A maximum over finitely many indices commutes with this supremum.
\end{proof}

As one application, take $c_j=z^j$ for $0\le j\le J$ and zero
thereafter, where $z$ is transcendental or has algebraic degree
greater than $J$. The powers are rationally independent, since a
relation would give a nonzero vanishing polynomial of degree at
most $J$. Corollary~\ref{cor:independent} and
Proposition~\ref{prop:prefix} give
$\mathcal E_D(c)=\Gamma(\alpha,s_J)$ exactly. Thus
\eqref{eq:variation} gives this exponent up to $o(1)$ uniformly
in the cutoff and the allowed $z$.

The next family includes rational lists for which the independence
argument is unavailable.

\begin{theorem}\label{thm:risinglimit}
Let $\lambda,a,b$ satisfy $\lambda(a)_{J+1}(b)_J(b-a)_J\ne0$
and put
\[
 T_J=\sum_{j=0}^J \lambda^j\frac{(a)_j}{(b)_j}\,F_j.
\]
Uniformly over $J$ and all such parameters,
\begin{equation}\label{eq:risingrank}
 \frac{\log R(T_J)}N
   = \frac1N\log\max_{i\le J}R(F_i)+o(1)
   = \Gamma(\alpha,s_J)+o(1).
\end{equation}
The supremum of normalized log rank over all nonzero forms in
the span of $F_0,\ldots,F_J$ also equals $\Gamma(\alpha,s_J)+o(1)$,
uniformly in $J$. The same assertions hold for each fixed $\phi$
in place of $R$ with $b_\phi(\alpha,p_0,s_J)$ in place of
$\Gamma(\alpha,s_J)$. If $J/D\to s$, the respective limits are
$\Gamma(\alpha,s)$ and $b_\phi(\alpha,p_0,s)$.
\end{theorem}
\begin{proof}
Fix $\phi$ and $\epsilon>0$, and take $y=g_\phi-\epsilon$.
Write $E$ for the cost of this truncated list. The same upper
bound as in Proposition~\ref{prop:prefix} gives $E\le b_{p_0}(s_J)$.
If $E>y$, the gap is below $\epsilon$. Otherwise an annihilator
attaining $E$ divides $C_{\phi,y,D}$. It has boundedly many roots
and degree $k\le(1-\eta)D$ for some fixed $\eta>0$. Thus for large
$D$ it satisfies the degree condition of Theorem~\ref{thm:truncated}
uniformly in $J$ and the parameters. Its order at the origin
exceeds $J$, giving $E\ge b_{p_0}(s_J)$.

The fixed-point conclusion follows from Theorem~\ref{thm:fixed}
and Proposition~\ref{prop:prefix}. For rank apply this argument to
the finite list in Theorem~\ref{thm:net}. The same list approximates
the suprema of both the costs and the profiles within $\epsilon$,
so \eqref{eq:variation} proves \eqref{eq:risingrank}. The upper
bound used for the costs applies to every list supported through
$J$, which gives the assertion for the span. Finally $\Gamma$
is continuous in $s$ by uniform approximation by finite maxima of
continuous profiles, and $s_J\to s$ if $J/D\to s$.
\end{proof}

Thus the reciprocal coefficients $1/(j+1)$ and the Catalan
coefficients $\binom{2j}{j}/(j+1)$ from
Theorem~\ref{thm:truncated} both attain the maximal exponent
of their initial span. For $J=D$ this is $g$ for rank.

\paragraph{A constraint on smaller exponents.}\label{par:drop}
Suppose $J/D\to s$ and the last nonzero coefficient is $c_J$.
Fix $z<\Gamma(\alpha,s)$ and consider all such lists with
$N^{-1}\log R(T)\le z$. Choose $\phi,y$ with
$z<y<b_\phi(\alpha,p_0,s)$. By \eqref{eq:variation} all those
lists eventually share $G=C_{\phi,y,D}$ as an annihilator.
Its degree $k$ is bounded by $(1-\eta)D$ for some $\eta>0$
and the number of roots is bounded. At each sufficiently large size
admitting such a list we have
\[
 m_{p_0}(G)\le J,\qquad k-m_{p_0}(G)>D-J.
\]
Indeed $b_\phi(\alpha,p_0,J/D)>y$ eventually, forcing the first
bound. The second is \eqref{eq:width}. For fixed $\phi$ replace
$\Gamma$ by $b_\phi(\alpha,p_0,\cdot)$ and invoke
Theorem~\ref{thm:fixed} instead.

\section*{Formal proofs and scope}

The Lean 4 library \texttt{SpechtRankExponents} starts with the
span of two-row polytabloids and identifies it with the harmonic kernel.
An orbit-sum argument proves that the $F_j$ span the invariant
trilinear forms. Together with their linear independence this gives
the unique coordinates of every such form. For the resulting statements
on the Specht module see \texttt{Net.Full.specht\_variational} and
\texttt{Net.Full.specht\_sparse}.

The library proves the spectral theorem needed in
Section~\ref{sec:rankformula}. It orders finite rectangular arrays by
restriction and takes the quotient by mutual restriction. The proof
of attainment adapts the comparison extension and the construction
of real-valued homomorphisms in
\cite[Propositions~4 and~5]{Schrijver}. Compactness
follows by taking coordinate limits along an ultrafilter. The formal
statements for the full spectrum require no additional hypotheses
about duality, topology or closure under field conjugation.

For the profile limit and concavity see \texttt{Block.point\_limit}
and \texttt{Block.envelope\_concave}. For the rational flag see
\texttt{Net.Full.finite\_weighted\_flag}. The formulas give no
procedure to enumerate the points or centres or to compute the
profiles numerically. The sources and an index of the proofs are
available at \url{https://github.com/ixixi/specht-rank-exponents}.

\paragraph{Computational assistance.}
OpenAI ChatGPT suggested extensions and proof arguments during
revision. OpenAI Codex assisted with proof development, the Lean
implementation and the preparation of the manuscript.

\end{document}